\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,graphicx}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
  bookmarksnumbered=true,pdflang={en},
  pdftitle={Prescribed Rational Points and Weierstrass Loci on Curves of Fixed Genus},
  pdfauthor={Santiago Pineda Montoya}]{hyperref}
\colorlet{ink}{black}
\colorlet{sea}{black!86}
\colorlet{grayt}{black!72}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{plain}
\newtheorem{mainresult}{Theorem}

\begin{document}
\title[Prescribed rational points]{Prescribed Rational Points and Weierstrass Loci on Curves of Fixed Genus}
\author{Santiago Pineda Montoya}
\address{Universidad Nacional de Colombia, Medell\'in, Colombia}
\email{sapinedamo@unal.edu.co}
\date{December 18, 2026}
\begin{abstract}
For every number field \(K\) and every \(g\ge2\) we determine which finite sets of affine pairs can be the entire rational locus of a genus \(g\) hyperelliptic curve with all rational points Weierstrass, allowing polynomial changes of coordinates. The possible sizes are \(0\) through \(2g+2\) with precisely \(2g+1\) omitted. The branch configurations are Zariski dense. The Jacobian can have geometric endomorphism ring \(\mathbb Z\) in every case. For positive sizes we can also make its rational group equal to its rational two-torsion. We verify the hypotheses of Smith's distribution theorem by comparing fixed spaces in the isogenous modules. A separate effective construction with a fixed elliptic quotient realizes up to \(g+1\) pairs in every genus \(g\ge4\). For a fixed cyclic projection we prescribe complete fibres including nonzero ordinates simultaneously over all extensions of degree at most \(D\). Allowing polynomial changes of coordinates, the same construction prescribes any finite Galois-stable set of geometric affine points over this entire family of fields. The exact threshold for simultaneous prescription is \(m>D\), where \(m\) is the projection degree. Existence uses the bounded-degree theorem of Vojta and Song--Tucker. Under a specified number-field \(abc\) inequality the construction is effective and the auxiliary equations admit a uniform description for large exponents.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
Given finitely many rational pairs, one can interpolate an equation through them in many ways. To recover exactly the given pairs one must also exclude every other rational solution, including points added by completion. We ask how much freedom remains in the genus, the degree of the projection and the choice of a fixed lower curve when imposing this global requirement.

Poonen \cite[Theorem 1.1]{Poonen} constructs a smooth projective geometrically integral curve over any global field with a prescribed number of rational points and a point over each completion. Santicola \cite[Theorems 1 and 5]{Santicola} addresses the coordinates themselves. Her projective formulation asks for a smooth embedded curve through a given finite subset of projective space with exactly that rational locus. For an acceptable plane configuration of \(h>1\) points, the construction in \cite[Sections 4--5, equation (3)]{Santicola} uses exponent and polynomial degree \(18h+3\), giving plane genus \((18h+2)(18h+1)/2\). Interpolation, a preliminary change of coordinates and a restriction on rational points via an elliptic curve already appear in that work, notably in Lemmas 6, 7 and 15.

Here we prescribe the genus itself in a linear range, impose a fixed gonality and obtain infinitely many geometric isomorphism classes for each admissible choice. We use smooth affine plane equations and their smooth projective models. The ordinary projective plane closure can be singular at infinity. In particular the genus comparison concerns two different geometric requirements. In the case of an empty set we make no requirement of local solubility.

A question on MathOverflow \cite{MO} asks which finite sets arise on a hyperelliptic equation. In the fixed projection formulation, a fibre with nonzero ordinate must contain a single pair of opposite ordinates and no third point. Theorems~\ref{thm:obsinterpolation} and~\ref{cor:obsprescribed} give a converse in all sufficiently large genera. This existence result makes no probabilistic assertion about a generic interpolant.

The exact classification for Weierstrass points uses different tools. Smith's work \cite{SmithI,SmithII} gives distributions of Selmer groups for suitable families of twists. One of his hyperelliptic applications uses the full symmetric Galois group, while the branch sets needed here can have many rational roots. Koymans and Morgan \cite{KM} construct rank-one Jacobians with split branch points and obtain twists with one pair of non-Weierstrass points. Gajovi\'c and Park \cite[Sections 2.4 and 3.3]{GP} discuss rank-zero elliptic quotients and rank-zero twists of hyperelliptic Jacobians. The use of local transvections to control the action on four-torsion also appears in Bartel and Morgan \cite[Propositions 2.15 and 7.12]{BM}. Our aim is to control the whole rational locus together with the Galois action on the branch points. We use Koymans and Morgan's local calculations and the parity theorem of Morgan \cite{Morgan}. For the rank-zero construction, we arrange quadratic and cubic orbits in one cyclic extension, then average fixed dimensions for lifts of each permutation to four-torsion. This allows every admissible number of rational branch points. More generally, Theorem~\ref{t:orbits} permits a prescribed Galois action on the finite roots when a finite inequality on its permutation module holds. This includes products of an odd-order group with a group of order at most two, together with further actions having noncentral involutions.

The first construction uses an elliptic curve with four rational branch values. Assigning the prescribed abscissas to zeros and poles accounts for most cardinalities. When precisely one unused degree remains, an unwanted rational linear factor would appear. We put a specified point over a third branch value and vary a quadratic factor instead. For the largest cardinality in even genus, a moving double zero leaves a free parameter after the third fibre has been fixed. These changes permit all cardinalities from zero through \(g+1\).

The second construction keeps the original projection and permits nonzero ordinates. It varies two pole multiplicities to realize an explicit progression of genera over number fields. For degree \(m\ge3\) over \(\mathbb Q\), one multiplicity suffices, and the lower bound for the polynomial degree divided by \(m\) is independent of \(m\). The only deep Diophantine input for this last effective assertion is a classical generalized Fermat theorem. For arbitrary number fields a different choice of auxiliary curve gives uniform existence without assuming a finite elliptic group. Neither construction assumes a height conjecture.

Section~\ref{s:setup} states the results. Section~\ref{s:strategy} gives the dependencies, and Section~\ref{s:tools} develops the specialization and geometric arguments. The proofs for arbitrary plane sets and prescribed fibres occupy Sections~\ref{s:hyp} and~\ref{s:super}. Section~\ref{s:effective} supplies explicit auxiliary curves. Section~\ref{s:sharp} treats the exact Weierstrass range. Section~\ref{s:bounded} studies all extensions of bounded degree and separates existence from effective enumeration. Section~\ref{s:examples} gives small certificates and explains the restrictions on the chosen models.

\section{Preliminaries and main results}\label{s:setup}
Let \(K\) be a number field, with algebraic closure \(\overline K\). A curve will mean a smooth projective geometrically integral curve unless a particular affine model is specified. Its geometric gonality is the least degree of a nonconstant morphism to \(\mathbb P^1\) over \(\overline K\). A Weierstrass point of a hyperelliptic curve of genus at least two is a ramification point of its degree-two map. We identify affine points with their images on the smooth completion. The coordinates \(U,V\) refer to the input plane, \(T,Y\) to a covering equation, and \(x,z\) to the fixed target. By effective construction of infinitely many curves we mean an algorithm producing any requested finite number of pairwise geometrically nonisomorphic examples.

\subsection{Arbitrary finite sets in the plane}
A split cubic elliptic curve will be written
\[
 E_{\delta,\lambda}\colon z^2=\delta x(x-1)(x-\lambda),
 \qquad \delta\in K^\times,\quad\lambda\in K\setminus\{0,1\}.
\]
We use the point at infinity as origin. The condition that \(E_{\delta,\lambda}(K)\) be finite allows extra torsion beyond the four branch points.

\begin{mainresult}[Prescribed Weierstrass points]\label{thm:prescribe}
Fix \(E_{\delta,\lambda}\) with \(E_{\delta,\lambda}(K)\) finite. For each integer \(g\) and finite set \(\mathcal A\) satisfying
\[
              g\ge4,\qquad \mathcal A\subset K^2,\qquad
              0\le h=|\mathcal A|\le g+1,
\]
there exist \(\rho\in K,\ J\in K[T]\) and infinitely many pairwise geometrically nonisomorphic hyperelliptic curves \(C/K\) of genus \(g\) with smooth affine models
\[
 T=U+\rho V,\qquad (V-J(T))^2=f(T),
 \qquad f\in K[T]\ \text{squarefree},\quad \deg f=2g+2 .
\]
All \(K\)-points lie in this chart and are Weierstrass points. In the original coordinates the complete locus and the degree of a morphism \(\phi:C\to E_{\delta,\lambda}\) defined over \(K\) satisfy
\[
 C(K)=\mathcal A,\qquad
 \deg\phi=
 \begin{cases}
   4 & (g,h)=(4,0),\\
   \lceil(g+1)/2\rceil & \text{otherwise}.
 \end{cases}
\]
The construction is effective given the finite target list. A suitable target and its list can be found effectively over every number field by Section~\ref{s:complete}. Over \(\mathbb Q\) one can always take \((\delta,\lambda)=(1,-1)\) with no additional input.
\end{mainresult}

The proof in Section~\ref{s:hyp} uses a polynomial automorphism to choose the degree-two projection. When the first coordinate must be retained, the fibres themselves impose a restriction.

\subsection{Prescribed fibres of a fixed projection}
Now fix disjoint finite subsets \(S,W\subset K\), and \(b_a\in K^\times\) for each \(a\in S\). For \(m\ge2\), let \(\mu_m(K)=\{\xi\in K:\xi^m=1\}\) and put
\[
 \mathcal P_m=\{(a,\xi b_a):a\in S,\ \xi\in\mu_m(K)\}
                    \cup\{(w,0):w\in W\}.
\]
These are the possible shapes of the nonempty rational fibres in a model \(Y^m=f(T)\). Write \(u_0=\max(2,|S|)\). A geometric cyclic cover need not have all its deck transformations defined over \(K\). Indeed, if \(b_a^m=f(a)\ne0\), another ordinate \(y\in K\) above \(a\) satisfies \((y/b_a)^m=1\). Conversely each such ratio yields a point. If \(f(w)=0\), the only ordinate is zero. We allow either or both sets to be empty.

\begin{mainresult}[Cyclic interpolation]\label{thm:obsinterpolation}
Let \(m,n\ge2\) be coprime. Suppose \(P\in K[x]\) is separable of degree \(n\), \(P(0)=1\), and the smooth model \(B\) of \(z^m=P(x)\) has finite \(B(K)\). Choose a positive integer \(s\) with \(sn\equiv-1\bmod m\). Put
\[
 \alpha=(sn+1)/m,\quad r_0=|W|+u_0,\quad
 L=\alpha r+nu,\quad d=sr+mu
\]
for any integers \(r\ge r_0\) and \(u\ge u_0\), also allowing \(u=0\) if \(\alpha=1\).
There exist infinitely many pairwise geometrically nonisomorphic curves \(C/K\) with affine equation \(Y^m=f(T)\), \(f\in K[T]\) squarefree, and a \(K\)-morphism \(\pi:C\to B\) such that
\[
\begin{gathered}
 C(K)=\mathcal P_m,\qquad \deg f=mL,\qquad \deg\pi=d,\\
 \operatorname{gon}_{\overline K}(C)=m,\qquad
 g(C)=\frac{(m-1)(mL-2)}{2}.
\end{gathered}
\]
In particular there is no \(K\)-point over infinity. The construction is effective given \(B(K)\). The possible \(L\) include all integers satisfying
\[
 L\ge\alpha r_0+nu_0+(\alpha-1)(n-1),
 \qquad\text{or}\qquad
 \alpha=1,\quad L\ge r_0 .
\]
\end{mainresult}

Section~\ref{s:super} proves this statement. We next remove the need to supply an auxiliary curve. The bounds in the first column below apply even when \(K\) contains all \(m\)-th roots of unity.

\begin{mainresult}[Uniform choices of target]\label{cor:obsprescribed}
For \(S,W,b_a\) as above and \(r_0=|W|+u_0\), the curves in Theorem~\ref{thm:obsinterpolation} with complete locus \(\mathcal P_m\) exist in the following ranges. Each target depends only on the column and \(m\).
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
 \toprule
 &\text{Every number field }K&\text{Effective over }\mathbb Q\\
 \midrule
 m=2,\quad g=L-1 &g\ge3|W|+8u_0+7 &g\ge2|W|+5u_0+1\\
 m=3 & L\ge2r_0+5u_0+4 &L\ge r_0\\
 m\ge4 & L\ge r_0 & L\ge r_0\\
 \bottomrule
\end{array}
\]
In particular, over every number field and without any rank hypothesis, any \(h\) prescribed affine pairs occur as the entire rational locus of infinitely many pairwise geometrically nonisomorphic hyperelliptic curves, with the coordinates and Weierstrass property of Theorem~\ref{thm:prescribe}, whenever
\[
                           g\ge 3h+23 .
\]
\end{mainresult}

Section~\ref{s:effective} proves both columns. For general \(K\) the proof uses finiteness without computing the auxiliary points. The sharper range and specified elliptic quotient in Theorem~\ref{thm:prescribe} require the separate elliptic construction.

\subsection{The exact range when the projection may vary}
The linear change of first coordinate in Theorem~\ref{thm:prescribe} is useful for controlling the degree of the elliptic quotient. Allowing arbitrary polynomial automorphisms instead gives the exact range of sizes of a purely Weierstrass rational locus.

\begin{mainresult}[All Weierstrass cardinalities]\label{thm:sharp}
Let \(K\) be any number field, \(g\ge2\), and \(\mathcal A\subset K^2\) finite of size \(h\). The following are equivalent.
\begin{enumerate}
\item A smooth affine plane curve over \(K\) has hyperelliptic completion \(C\) of genus \(g\) with \(C(K)=\mathcal A\), all of whose points are Weierstrass points.
\item The size satisfies
\[
                   0\le h\le 2g+2,\qquad h\ne 2g+1.
\]
\end{enumerate}
For each admissible size one can effectively construct infinitely many pairwise geometrically nonisomorphic examples. Their geometric branch configurations are Zariski dense in the space of unordered \(2g+2\) distinct points on the line modulo projectivities. The affine equation is a polynomial change of coordinates of \(Y^2=f(T)\) with \(f\) squarefree of degree \(2g+2\). Writing \(J_C=\operatorname{Jac}C\), one can require
\[
 \operatorname{End}_{\overline K}(J_C)=\mathbb Z,\qquad
 h>0\ \Longrightarrow\ J_C(K)=J_C[2](K).
\]
\end{mainresult}

Section~\ref{s:sharp} proves this result. The necessary restrictions count branch points, independent of the affine presentation. In the converse the projection and the change of coordinates may depend on the chosen curve. In particular the simple Jacobians of Theorem~\ref{thm:sharp} do not admit the elliptic quotient in Theorem~\ref{thm:prescribe}.

\subsection{Simultaneous control over all extensions of bounded degree}
For a finite extension \(E/K\) write \(\mathcal P_m(E)\) for the same fibre set with \(\mu_m(E)\) in place of \(\mu_m(K)\). Fix a finite extension \(M/K\) in \(\overline K\). We allow the auxiliary field \(M\) to contain any prescribed finite list of extensions.

\begin{mainresult}[The degree threshold]\label{t:degree}
Fix \(S,W,b_a\) as in Theorem~\ref{thm:obsinterpolation}, and integers \(D\ge1\), \(m\ge2\). The following property is achievable on a smooth model of a squarefree equation \(Y^m=f(T)\) over \(K\) of projection degree \(m\) if and only if \(m>D\).
\begin{equation}\label{eq:allfields}
 C(E)=\mathcal P_m(E)\qquad
 \text{for every } K\subseteq E\subseteq\overline K
 \text{ with }[EM:M]\le D .
\end{equation}
When \(m>D\), put
\[
 j=1+\left\lfloor\frac{2D}{m-1}\right\rfloor,\quad
 n=jm-1,\quad u_D=\max(D+1,|S|),\quad r_D=|W|+u_D.
\]
There are infinitely many pairwise geometrically nonisomorphic examples for each integer \(L\) in the following range, with the indicated geometric invariants.
\[
 \begin{gathered}
 L\ge
 \begin{cases}
 r_D& j=1,\\
 jr_D+nu_D+(j-1)(n-1)& j=2,3,
 \end{cases}\\
 \deg f=mL,\qquad \operatorname{gon}_{\overline K}C=m,\qquad
 g(C)=\frac{(m-1)(mL-2)}{2}.
 \end{gathered}
\]
Existence is unconditional. Under Hypothesis~\ref{h:abc} the construction is effective for all \(K,M,m,D\) in this range.
\end{mainresult}

Taking \(M=K\) controls every extension of relative degree at most \(D\). At \(D=1\) the three choices of \(j\) reproduce the general column of Theorem~\ref{cor:obsprescribed}. The degree threshold is sharp even for empty data. The bounds on \(L\) are sufficient.

Finally we allow the prescribed points to have different residue fields. A finite set in \(\overline K^2\) is called Galois-stable if it is invariant under every automorphism of \(\overline K\) fixing \(K\).

\begin{mainresult}[Prescribed closed points]\label{t:closed}
Let \(\mathcal A\subset\overline K^2\) be a finite Galois-stable set of size \(h\). For every \(m>D\) take the range of \(L\) in Theorem~\ref{t:degree} with \(u_D=D+1,\ r_D=h+D+1\). In this range there are infinitely many pairwise geometrically nonisomorphic examples with the same degrees, genus and gonality, having equations over \(K\)
\[
 T=U+\rho V,\qquad (V-J(T))^m=f(T),\qquad
 \rho\in K,\quad J,f\in K[T],\qquad f\ \text{squarefree}.
\]
In the original coordinates their complete point sets satisfy
\[
 C(E)=\mathcal A\cap E^2
 \qquad(K\subseteq E\subseteq\overline K,\ [EM:M]\le D).
\]
Every point of \(\mathcal A\) may be made totally ramified. Alternatively, if \(m\) is prime and \(m-1>\max(2D,D[M:\mathbb Q])\), one may require \(J=0\), so only a linear coordinate change is used. Both constructions are effective under Hypothesis~\ref{h:abc}.
\end{mainresult}

\section{Proof strategy and dependencies}\label{s:strategy}
The arrows indicate which ingredients enter each step. Blue dashed boxes mark external inputs and dotted borders mark hypotheses. Solid borders identify arguments developed below. The first construction uses the finite target to exclude unwanted fibres and the unique projection to distinguish the resulting curves.

\tikzset{
  pathbox/.style={draw=black!55,rounded corners=2pt,align=center,
    text width=.262\linewidth,minimum height=11mm,inner sep=3pt,
    font=\small,fill=white},
  published/.style={pathbox,draw=citeblue,dashed,fill=blue!4},
  assumption/.style={pathbox,densely dotted,draw=orange!70!black},
  outcome/.style={pathbox,very thick,fill=black!5},
  implication/.style={-{Stealth[length=1.8mm]},draw=black!72,line width=.55pt}}
\begin{center}
\begin{tikzpicture}[x=.326\linewidth,y=1.65cm]
\node[published] (hilb) at (0,2) {Hilbert irreducibility\\\cite{EMSW}};
\node[published] (hurwitz) at (1,2) {Riemann--Hurwitz\\\cite{Stacks}};
\node[assumption] (finite) at (2,2) {Finite group\\\(E_{\delta,\lambda}(K)\)};
\node[pathbox] (spec) at (0,1) {Specialization\\Lemma~\ref{lem:hilbert}};
\node[pathbox] (pencil) at (1,1) {Unique projection\\Lemma~\ref{lem:geometry}};
\node[pathbox] (pull) at (2,1) {Elliptic pullback\\Lemma~\ref{lem:pull}};
\node[pathbox] (cases) at (0,0) {Branch allocation\\Sections~\ref{s:scalar}--\ref{s:extra}};
\node[outcome] (answer) at (1,0) {Weierstrass locus\\Theorem~\ref{thm:prescribe}};
\node[pathbox] (rat) at (2,0) {Target over \(\mathbb Q\)\\Lemma~\ref{lem:ell}};
\foreach \a/\b in {hilb/spec,hurwitz/pencil,finite/pull,spec/cases,pencil/pull,pencil/answer,cases/answer,rat/answer}
 \draw[implication] (\a)--(\b);
\draw[implication] (pull.south west)--(answer.north east);
\end{tikzpicture}
\end{center}

For the cyclic construction, the same specialization lemma first supplies polynomials with prescribed values and then removes the unwanted fibres. The lower row distinguishes the existence argument over arbitrary number fields from the effective target calculation over \(\mathbb Q\).

\begin{center}
\begin{tikzpicture}[x=.326\linewidth,y=1.65cm]
\node[pathbox] (spec) at (0,2) {Specialization\\Lemma~\ref{lem:hilbert}};
\node[assumption] (finite) at (1,2) {Finite set\\\(B(K)\)};
\node[pathbox] (geom) at (2,2) {Unique projection\\Lemma~\ref{lem:geometry}};
\node[pathbox] (inter) at (0,1) {Interpolation\\Section~\ref{s:values}};
\node[outcome] (answer) at (1,1) {Cyclic covers\\Theorem~\ref{thm:obsinterpolation}};
\node[pathbox] (move) at (2,1) {Branch variation\\Section~\ref{s:avoid}};
\node[published] (falt) at (0,0) {Finiteness over \(K\)\\Faltings \cite{Faltings}};
\node[outcome] (ranges) at (1,0) {Uniform ranges\\Theorem~\ref{cor:obsprescribed}};
\node[pathbox] (small) at (2,0) {Rational targets\\Section~\ref{s:qtargets}};
\foreach \a/\b in {spec/inter,finite/answer,geom/move,inter/answer,move/answer,answer/ranges,falt/ranges,small/ranges}
 \draw[implication] (\a)--(\b);
\end{tikzpicture}
\end{center}

For the rational targets Lemma~\ref{lem:ell} applies two-isogeny descent \cite{ST} and reduction \cite{Sil}. In higher degrees the only further Diophantine input is the theorem of Darmon and Merel \cite{DM}.

The last argument uses the same local collisions for two purposes. Their inertia supplies the full collection of symmetric matrices, while switching the local twist at one place changes the Selmer parity. The split genus-one case also supplies the target for Theorem~\ref{thm:prescribe} over arbitrary number fields. Corollary~\ref{c:extension} uses the proof of Theorem~\ref{thm:obsinterpolation} over the larger field.

\begin{center}
\begin{tikzpicture}[x=.326\linewidth,y=1.8cm]
\node[published] (kum) at (0,3) {Kummer maps\\\cite[Lemma 2.1]{KM}};
\node[pathbox] (crt) at (1,3) {Root collisions\\\eqref{eq:collision}};
\node[published] (par) at (2,3) {Local parity\\\cite{KM,Morgan}};
\node[pathbox] (four) at (0,2) {Four-torsion\\Lemma~\ref{l:kernel}};
\node[pathbox] (fav) at (0,1) {Fixed spaces\\Lemma~\ref{l:favored}};
\node[published] (smi) at (1,2) {Twist distribution\\\cite{SmithI,SmithII}};
\node[pathbox] (ev) at (2,2) {Choice of even\\Selmer parity};
\node[pathbox] (zero) at (1,1) {Minimal Selmer\\Proposition~\ref{p:twist}};
\node[published] (shape) at (2,1) {Endomorphisms\\\cite[Lemma 2.6]{KM}};
\node[outcome] (ell) at (0,0) {Elliptic target\\Theorem~\ref{thm:prescribe}};
\node[outcome] (full) at (1,0) {Exact sizes\\Theorem~\ref{thm:sharp}};
\node[published] (empty) at (2,0) {Local exclusion\\for \(h=0\) \cite{Zarhin}};
\foreach \a/\b in {kum/four,crt/four,crt/ev,par/ev,four/fav,fav/zero,smi/zero,ev/zero,zero/ell,zero/full,shape/full,empty/full}
 \draw[implication] (\a)--(\b);
\end{tikzpicture}
\end{center}

Theorems~\ref{t:degree} and~\ref{t:closed} require a finite list of target points of bounded degree. The upper row supplies finiteness. The lower row gives a separate route to an explicit list.
\begin{center}
\begin{tikzpicture}[x=.326\linewidth,y=1.76cm]
\node[published] (con) at (0,1) {Contraction\\\cite{Voj,Song,Der}};
\node[pathbox] (fin) at (1,1) {Finite targets\\Lemma~\ref{l:targets}};
\node[pathbox] (spec) at (2,1) {Specialization\\Lemma~\ref{lem:hilbert}};
\node[assumption] (abc) at (0,0) {Number-field \(abc\)\\Hypothesis~\ref{h:abc}};
\node[pathbox] (height) at (1,0) {Explicit list\\Proposition~\ref{p:list}};
\node[outcome] (goal) at (2,0) {All extensions\\Theorems~\ref{t:degree}, \ref{t:closed}};
\foreach \a/\b in {con/fin,fin/goal,spec/goal,abc/height,height/goal}
 \draw[implication] (\a)--(\b);
\end{tikzpicture}
\end{center}

\section{Specialization and the covering pencil}\label{s:tools}
The two arguments require rational parameters preserving several irreducibilities at once. We record the integral form to justify sequences tending to infinity in a fixed complex embedding.

\begin{lemma}\label{lem:hilbert}
Let finitely many polynomials in \(K(v)[T]\) be irreducible and of positive \(T\)-degree. There are integers \(v\) of arbitrarily large absolute value preserving all these degrees and irreducibilities, avoiding any prescribed finite exceptional set. Moreover, given nonzero values at a finite set \(S\subset K\), an irreducible polynomial of any degree \(k\ge\max(2,|S|)\) can be chosen to take these values and to avoid a finite set of nonconstant irreducible factors.
\end{lemma}
\begin{proof}
Clear denominators and remove the content in \(K[v]\) in each case. Gauss's lemma gives irreducible bivariate polynomials. The exceptional specializations lie in a finite union of thin sets and a finite set by Hilbert irreducibility in the form of \cite[Theorem 2.9 and Propositions 2.10--2.11]{EMSW}. This union is thin and cannot contain all integers even after adjoining a finite interval.

For the second assertion, take the interpolant \(I\) of degree less than \(|S|\) by Lagrange interpolation, using \(I=1\) for empty \(S\). Choose \(\eta\notin S\) with \(I(\eta)\ne0\) and put \(V=(T-\eta)^{k-|S|}\prod_{a\in S}(T-a)\). The polynomial \(I+vV\) is primitive as a polynomial in \(v\) over \(K[T]\), and linear in \(v\), so is irreducible there. It has \(T\)-degree \(k\), hence remains irreducible over \(K(v)\). For clarity, the general linear argument used throughout is
\[
 \begin{gathered}
 \gcd(A_0,A_1)=1,\quad A_1\ne0,\quad
 \max(\deg A_0,\deg A_1)>0\\
 \Longrightarrow\quad A_0(T)+v A_1(T)\ \text{irreducible in }K(v)[T].
 \end{gathered}
\]
Indeed a factorization over \(K[T,v]\) has a factor independent of \(v\), which must divide both coefficients. The positive \(T\)-degree then precludes nonconstant content in \(K[v]\), so Gauss's lemma applies a second time. For \(I+vV\), coprimality holds at all possible zeros of \(V\) by the nonzero prescribed values and the choice of \(\eta\). A common factor of two distinct specializations divides their difference, a nonzero multiple of \(V\), and then divides \(I\). Thus each forbidden factor eliminates at most one parameter. The first assertion, with these finitely many parameters and \(0\) removed, gives the required degree and factor avoidance.
\end{proof}

To distinguish the resulting curves we use an elementary uniqueness criterion for their maps to the line. It also excludes factorization through a map of smaller degree for composite \(m\).

\begin{lemma}\label{lem:geometry}
For \(m\ge2\) and squarefree \(f\in K[T]\) of degree \(mL\) with \(L\ge2\) and \((m,L)\ne(2,2)\), the smooth model \(C\) of \(Y^m=f(T)\) is geometrically integral and has genus \((m-1)(mL-2)/2\). Every nonconstant geometric map to the line of degree at most \(m\) is a fractional linear transform of \(T\). Consequently an isomorphism between two such curves of the same \(m\) carries their branch sets into each other by a projective transformation.
\end{lemma}
\begin{proof}
At a simple root, the polynomial in \(Y\) is Eisenstein over the local ring of the geometric line. This gives degree \(m\), geometric integrality and total ramification. Affine smoothness follows because a simultaneous zero of both partial derivatives on the curve would have \(Y=f=f'=0\). Away from the roots the projection is unramified. Write \(\operatorname{lc}\) for the leading coefficient. In coordinates \(t=1/T,\ y=Yt^L\) the second chart is
\[
          y^m=t^{mL}f(1/t),\qquad
          y^m\big|_{t=0}=\operatorname{lc}(f)\ne0.
\]
The \(m\) distinct values of \(y\) have \(my^{m-1}\ne0\), so each point is smooth with local parameter \(t\). These two charts together are finite over the projective line, being monic over each chart of the line. They therefore give the whole proper smooth model. In particular infinity contributes no ramification. Riemann--Hurwitz \cite[Tag 0C1B]{Stacks} gives
\(2g-2=-2m+mL(m-1)\), so \(2g=(m-1)(mL-2)\). In particular \(g=L-1\) for a double cover.

Over \(\overline K\) let \(\tau\) multiply \(Y\) by a primitive \(m\)-th root of unity. If \(q\colon C\to\mathbb P^1\) has degree \(e\le m\), then \(q\) and \(q\circ\tau\) coincide at the \(mL\) ramification points. If distinct, the pullback of the diagonal, of bidegree \((1,1)\), has degree \(2e\). Indeed its defining determinant is a nonzero section of the tensor product of the two pullbacks of \(\mathcal O(1)\). This is impossible whenever \(mL>2e\). The fixed field of \(\tau\) is \(\overline K(T)\), since the extension has degree \(m\) and \(\tau\) has order \(m\). Thus when \(mL>2e\), the map factors through \(T\), and multiplicativity of degrees gives \(e=m\) and a degree-one factor. In particular no map of degree below \(m\) exists.

It remains to justify uniqueness when \(L=2,\ e=m\ge3\). Suppose \(q\circ\tau\ne q\). We also have \(q\circ\tau^2\ne q\). Otherwise for odd \(m\) we would have invariance under \(\tau\), since \(2\) is invertible modulo \(m\). For even \(m\), the subgroup generated by \(\tau^2\) has order \(m/2\). The field \(\overline K(T,V)\), \(V=Y^{m/2}\), is fixed by this subgroup and has degree two over \(\overline K(T)\) because \(f\) has a simple zero. It is exactly the fixed field by the degree formula. Factoring \(q\) through this quotient gives a map of degree \(m/(m/2)=2\) on \(V^2=f(T)\). That cover has \(2m>4\) branch points, so the already proved strict case forces its degree-two map to factor through \(T\), again impossible.

Let \(\mathcal L=q^*\mathcal O(1)\) and let \(R\) be the sum of the \(2m\) ramification points, each with coefficient one. For \(i=1,2\) the coincidence divisor for \(q,q\circ\tau^i\) is precisely \(R\), by equality of degrees. Therefore
\[
 \mathcal L\otimes\tau^*\mathcal L\simeq\mathcal O(R)
      \simeq\mathcal L\otimes(\tau^2)^*\mathcal L,
 \qquad \mathcal L\simeq\tau^*\mathcal L.
\]
The last isomorphism follows by cancellation and inverse pullback. We have \(h^0(\mathcal L)=2\), since three independent sections would give two independent sections vanishing at a chosen point and thus a nonconstant ratio of degree at most \(m-1\). Here a ratio is nonconstant by linear independence, and its pole divisor is bounded by the divisor of the denominator after the common zero has been removed. The two pullbacks of the coordinate sections by \(q\) thus form a basis of \(H^0(C,\mathcal L)\). Identifying \(\tau^*\mathcal L\) with \(\mathcal L\) gives a second basis from \(q\circ\tau\). A change of basis yields \(q\circ\tau=\sigma\circ q\) for a nonidentity projectivity \(\sigma\). The images under \(q\) of all \(2m\) ramification points are fixed by \(\sigma\). A projectivity other than the identity has at most two fixed points and each fibre has degree \(m\), so exactly two such values occur with \(m\) distinct points each. Take them as \(0,\infty\). Then \(q\circ\tau=\kappa q\) for a constant \(\kappa\ne0\), and \(q\) has a simple zero or simple pole at each ramification point. The parameter \(Y\) there is multiplied by the same primitive root \(\zeta_m\) at every point. At a zero the initial term of \(q\) is \(aY\), \(a\ne0\), so \(\kappa a=a\zeta_m\). At a pole the initial term is \(bY^{-1}\), \(b\ne0\), so \(\kappa b=b\zeta_m^{-1}\). The two identities force \(\zeta_m^2=1\), impossible for \(m\ge3\). This completes uniqueness. Applying it to the projection transported by an isomorphism proves the last assertion.
\end{proof}

We use two consequences repeatedly. For branch points \(x_i\) which are pairwise distinct, the nonzero number
\[
       \frac{(x_1-x_2)(x_3-x_4)}{(x_1-x_3)(x_2-x_4)}
\]
is unchanged under fractional linear transformations. If such numbers tend to zero, there must be infinitely many branch configurations up to projective equivalence, since any finite collection has only finitely many such ratios. Alternatively, if three distinct branch points stay fixed, a finite collection up to equivalence can give only finitely many actual configurations containing the three points. Each ordered source triple determines at most one transformation onto the fixed triple. Over number fields this is also a finite algorithm to discard equivalent configurations, using exact arithmetic in a splitting field. More explicitly, fix one ordered triple in the first set. Enumerate all ordered triples of distinct points of the second set and test the corresponding unique projectivities on the full first set. By Lemma~\ref{lem:geometry}, a negative test certifies geometric nonisomorphism. We may discard every positive test since we prove infinitude of inequivalent branch sets.

For use in varying the branch sets, fix an embedding \(K\hookrightarrow\mathbb C\). If polynomials \(F_j\) of fixed degree converge coefficientwise to \(F\) of the same degree, every root \(\theta\) of \(F\) is approached by roots of \(F_j\), even if \(\theta\) is multiple. Indeed, after division by the leading coefficients, the remaining coefficients are bounded by some \(M>0\). Every root has modulus at most \(1+M\), since beyond that radius the leading term dominates the sum of the lower terms by a geometric series. If an infinite subsequence avoided a disc about \(\theta\), order its roots with multiplicity and extract a further subsequence on which all roots converge. Passing to the limit in the product of monic linear factors gives the monic normalization of \(F\) with no zero at \(\theta\), a contradiction. Choosing a nearest root at each index gives the claimed convergence.

\section{A construction using three rational fibres}\label{s:hyp}
First we handle the pullback to \(E_{\delta,\lambda}\). Write \(\mathcal X\) for the finite set of nonzero finite \(x\)-coordinates of its \(K\)-points. In particular \(1,\lambda\in\mathcal X\). The ability to arrange one rational point in a fibre over \(1\) will be crucial.

\subsection{Accounting for the even parts}
Let \(A,B,H,N\in K[T]\) be pairwise coprime, squarefree and nonzero. Constants are allowed. Let \(F=AH^2,\ D=BN^2\) have equal degree \(d\), and fix \(c\in K^\times\). Put
\begin{equation}\label{eq:pull}
 M_x=cF-xD,\qquad f=\delta cAB M_1 M_\lambda .
\end{equation}
Here \(B\) denotes a polynomial only in this section. The following test includes the values at the zeros of the square factors where cancellation would otherwise lose information.

\begin{lemma}\label{lem:pull}
Suppose each \(M_x\), \(x\in\mathcal X\), has degree \(d\) and no \(K\)-root, except that \(M_1\) may have one simple \(K\)-root \(w\). Suppose \(M_1,M_\lambda\) are squarefree and \(f(t)\) is nonsquare at every \(K\)-root \(t\) of \(HN\). If \(\deg A+\deg B+2d=2g+2\) with \(g\ge2\), the smooth curve \(Y^2=f(T)\) has genus \(g\). Its \(K\)-points have \(Y=0\), with \(T\) precisely the \(K\)-roots of \(AB\) together with \(w\) when present. It maps to \(E_{\delta,\lambda}\) with degree \(d\).
\end{lemma}
\begin{proof}
At a root of \(A\) or \(B\) neither moving factor vanishes, since \(F,D\) are coprime and \(1,\lambda\) are nonzero. A common root of \(M_1,M_\lambda\) would be a common root of \(F,D\) by subtraction. Thus \(f\) is squarefree of the indicated degree and Lemma~\ref{lem:geometry} applies. On the open set \(BN\ne0\) the map is
\[
 x=\frac{cF}{D},\qquad z=\frac{YH}{B^2N^3}.
\]
Indeed \(\delta x(x-1)(x-\lambda)=\delta cF M_1M_\lambda/D^3=z^2\). It extends from the smooth curve to the proper target \cite[Tag 0BXZ]{Stacks}. Writing \(\phi\) for this extension, the identity of functions \(x\circ\phi=(cF/D)\circ T\) holds on the complete curve. The rational function \(cF/D\) has degree \(d\), since the numerator and denominator are coprime of degree \(d\). The maps \(T\) on \(C\) and \(x\) on \(E_{\delta,\lambda}\) each have degree two, so \(2\deg\phi=2d\).

The substitutions for \(z\) alone need not determine a point at a zero of a cancelled factor. Direct evaluation of \eqref{eq:pull} at \(t\in K\) gives
\[
 f(t)=
 \begin{cases}
   \delta c\lambda A(t)B(t)^3N(t)^4 & H(t)=0,\\
   \delta c^3 A(t)^3 B(t)H(t)^4 & N(t)=0.
 \end{cases}
\]
These follow from \(M_x(t)=-xD(t)\) in the first case and \(M_x(t)=cF(t)\) in the second. Neither value is zero by pairwise coprimality.

A rational point at infinity would give \(x=c\operatorname{lc}(F)/\operatorname{lc}(D)\), finite and nonzero. This coordinate would belong to \(\mathcal X\) because the extended map is defined over \(K\). But equality to any element of \(\mathcal X\) would annul \(c\operatorname{lc}(F)-x\operatorname{lc}(D)\), lowering the degree of \(M_x\). On the affine line a zero of \(HN\) gives no rational point by assumption. A root of \(AB\) gives exactly one. Elsewhere \(x\) is finite and nonzero and therefore must lie in \(\mathcal X\), forcing the possible zero of \(M_1\). It gives exactly one point as well.
\end{proof}

\subsection{The scalar family and the empty set in genus four}\label{s:scalar}
We prove Theorem~\ref{thm:prescribe}, using the rational target calculation in Lemma~\ref{lem:ell} below when \(K=\mathbb Q\). For two distinct input pairs \((u_i,v_i),(u_j,v_j)\), equality of the transformed abscissas implies \(\rho(v_i-v_j)=u_j-u_i\). This excludes one value if \(v_i\ne v_j\), and none otherwise. Choose \(\rho\) avoiding all these exclusions and write \(W\) for the resulting \(h\) abscissas. Interpolate \(J\) with \(J(U+\rho V)=V\) on the input, taking \(J=0\) if the input is empty. The map \((U,V)\mapsto(T,Y)=(U+\rho V,V-J(T))\) has polynomial inverse
\[
                      V=Y+J(T),\qquad U=T-\rho V .
\]
Thus we need to realize exactly the points \((w,0)\) for \(w\in W\).

Write \(g=2d-1-\epsilon\) with \(\epsilon=0\) for odd genus and \(\epsilon=1\) for even genus. Thus \(d=\lceil(g+1)/2\rceil\ge3\). Apart from the empty set in genus four, we will use
\[
 a=d-2\epsilon,\quad \deg A=a,\quad \deg B=d,\quad
 N=1,\quad H=\begin{cases}1&\epsilon=0,\\ T-r&\epsilon=1.\end{cases}
\]
Here \(r\) is outside \(W\), and will either be fixed or vary. These choices give \(a+3d=2g+2\). The unused degree is
\[
                     R=a+d-h=g+1-\epsilon-h\ge-\epsilon.
\]

The integer \(R\) measures the number of unused places in the zero and pole polynomials if every prescribed point is assigned to one of them. An irreducible factor of degree at least two may occupy any block of unused places without creating a new \(K\)-root. One unused place needs a different argument, and \(R=-1\) forces some prescribed point into another fibre.

Suppose \(R=0\) or \(R\ge2\) and \((g,h)\ne(4,0)\). Allocate \(R=i+j\), with \(0\le i\le a,\ 0\le j\le d,\ i,j\ne1\). For \(R=0\) or \(2\le R\le d\) take \(i=0\). For \(R=d+1\) take \(i=2\), \(j=d-1\), since \(a=1\) would force the excluded empty set. For larger \(R\) use \(j=d\), so \(2\le i=R-d\le a\). This exhausts the interval because \(R\le a+d\). In particular if \(W=\varnothing\), both capacities are filled entirely by nonrational roots except in the separately treated case \(a=1\). At the other extreme \(h=g+1\) gives \(R=0\) in odd genus and \(R=-1\) in even genus. Split \(W\) into sets of sizes \(a-i,d-j\). Use the corresponding products of linear factors for \(A,B\), filling positive residual degrees with distinct irreducible factors by Lemma~\ref{lem:hilbert}. In particular no additional \(K\)-roots occur.

Fix \(r\in K\setminus W\) when \(\epsilon=1\). It avoids the nonsplit residual factors as these have no \(K\)-roots. For every \(x\in\mathcal X\), the polynomial \(cF-xD\) is irreducible over \(K(c)\) and has degree \(d\) in \(T\). This follows by the primitive linear argument of Lemma~\ref{lem:hilbert}. When \(H=T-r\), we have
\[
                    f(r)=\delta c\lambda A(r) B(r)^3 .
\]
This has order one at \(c=0\), so \(Z^2-f(r)\) is irreducible over \(K(c)\). By Lemma~\ref{lem:hilbert} we may preserve all these irreducibilities and degrees for integers \(c\) of unbounded absolute value. The hypotheses of Lemma~\ref{lem:pull} hold since irreducibles are separable in characteristic zero.

For the excluded pair \((4,0)\) use \(d=4,\ A=1\), two distinct irreducible quadratics \(B,H\) and \(N=T\). Then \(\deg f=0+2+8=10\), and the scalar argument applies with one change. The only rational zero of \(HN\) is \(0\), where
\[
                      f(0)=\delta c^3 B(0)H(0)^4 .
\]
Its order at \(c=0\) is three, still odd. Thus this case has empty rational locus as required.

In both scalar families \(F\) has at least two distinct geometric roots. For \(a=1\) the additional root comes from \(H\), and in the exceptional case the two roots are those of \(H\). As \(|c|\to\infty\), each of \(F-D/c,\ F-\lambda D/c\) has a root tending to each of two chosen roots of \(F\). This holds also at multiple roots by continuity of the multiset of complex roots, since the leading coefficient converges to a nonzero value. The selected four roots are distinct by coprimality and separability. Call the two roots near the first limit \(x_1,x_2\) and those near the second \(x_3,x_4\). In the ratio of Section~\ref{s:tools} both numerator differences tend to zero and the denominator tends to the square of the nonzero difference of the two limits. This gives infinitely many geometric classes.

\subsection{One unused degree}\label{s:unused}
Suppose \(R=1\). Here \(h=a+d-1\ge3\). Putting one point over \(1\) instead of a zero or pole frees a second place, so a quadratic factor can occupy both places. Mark \(w\in W\) and divide the other abscissas into sets of sizes \(a\) and \(d-2\), defining monic split polynomials \(A\) and \(B_0\) with these roots. Fix \(r\notin W\) if needed. For a parameter \(v\) put
\[
 V_v=\eta(T-w)^2+1+v(T-w),\quad B=B_0 V_v,\qquad
 c=B_0(w)/F(w).
\]
Choose \(\eta\in K^\times\) avoiding \(\{c/x:x\in\mathcal X\}\) so that every \(M_x\) has full degree. The quadratic is irreducible over \(K(v)\) by primitivity and linearity in \(v\). The condition \(M_1(w)=0\) now holds identically. For \(x\ne1\) in \(\mathcal X\), the coefficient of \(v\) in \(M_x\) is \(-xB_0(T)(T-w)\), whose roots do not annul the constant term. At the roots of \(B_0\) that term equals \(cF\ne0\), and at \(w\) it is \((1-x)B_0(w)\ne0\). For \(x=1\), divide \(M_1\) by \(T-w\) to obtain
\[
 \frac{cF-B_0(\eta(T-w)^2+1)}{T-w}-vB_0.
\]
The numerator of the first term vanishes at \(w\) since \(cF(w)=B_0(w)\). At any root \(t\) of \(B_0\) the quotient equals \(cF(t)/(t-w)\ne0\), proving coprimality also in this case.

Consequently \(M_x\) for \(x\ne1\) and \(M_1/(T-w)\) are generically irreducible of degrees \(d\) and \(d-1\ge2\). In even genus \(B(r)\) is affine linear in \(v\) with slope \(B_0(r)(r-w)\ne0\), so \(\delta c\lambda A(r)B(r)^3\) has an odd-order zero. Preserving the corresponding quadratic irreducibility together with the preceding polynomials gives infinitely many integral \(v\) as before. The irreducible quadratic avoids all fixed linear factors. The residual irreducible factor of \(M_1\) cannot vanish at \(w\), which is therefore simple. Lemma~\ref{lem:pull} proves the assertion for each such specialization.

Here \(h=a+d-1\ge3\) provides three fixed branch points. Distinct specializations of \(V_v\) are coprime, because any common root would be \(w\), where \(V_v=1\). Their zeros give infinitely many actual branch sets, and hence infinitely many geometric classes.

\subsection{One more point than the zero and pole degrees}\label{s:extra}
Only \(R=-1\) remains. Then \(g\) is even and \(h=g+1\). Mark \(w\in W\) and use all \(a+d\) remaining elements as the roots of the monic split polynomials \(A,B\). Now vary \(r\) and put
\[
 k=\frac{B(w)}{A(w)},\qquad c=\frac{k}{(w-r)^2},\qquad
 Q_x=(w-r)^2 M_x=k A(T)(T-r)^2-xB(T)(w-r)^2 .
\]
Put \(U_1=kA(T)\), \(U_2=xB(T)\). As a quadratic in \(r\) over \(K(T)\), \(Q_x\) has coefficients \(U_1-U_2,\ -2(U_1 T-U_2 w),\ U_1 T^2-U_2 w^2\) in descending order. Its discriminant satisfies
\[
 \frac{\operatorname{disc}_r(Q_x)}{4}
  =(U_1T-U_2w)^2-(U_1-U_2)(U_1T^2-U_2w^2)
  =kxA(T)B(T)(T-w)^2.
\]
This is nonsquare since every root of \(AB\) is simple and different from \(w\). Its quadratic coefficient \(kA-xB\) is nonzero by degree. To determine its content over \(K[T]\), a common zero \(t\) of the coefficients would give an identity of two scalar multiples of \((t-r)^2,(w-r)^2\). The scalars cannot both vanish. Thus \(t=w\) and \(x=1\). In this case the derivative with respect to \(T\) at \(w\) is
\[
           (kA'(w)-B'(w))(w-r)^2+2kA(w)(w-r),
\]
which is not identically zero. Hence the entire content is \(T-w\) up to a unit. Gauss's lemma in the two variables proves irreducibility over \(K(r)\) of \(Q_x\) for \(x\ne1\) and \(Q_1/(T-w)\). Their degrees are \(d\) and \(d-1\), since the full leading coefficient is \(k-x(w-r)^2\).

The value
\[
              f(r)=\frac{\delta k\lambda A(r)B(r)^3}{(w-r)^2}
\]
is nonsquare over \(K(r)\) because \(a\ge1\) and any root of \(A\) gives valuation one. Apply Lemma~\ref{lem:hilbert} to \(Z^2-f(r)\), \(Q_1/(T-w)\) and the \(Q_x\) with \(x\ne1\), excluding \(r\in W\) and all zeros of the displayed leading coefficients. The residual degrees are at least two, so this also ensures that the prescribed zero at \(w\) is simple. The factor \((w-r)^2\) is now a nonzero scalar. This proves the point assertion by Lemma~\ref{lem:pull}. Finally choose a root of \(Q_\lambda\) in each specialization. A fixed such root \(t\) can occur for at most two choices of \(r\), by the content computation for \(x=\lambda\). There are infinitely many branch sets containing the fixed triple from \(W\), as needed.

All parameter exclusions above are decidable by factorization and arithmetic over \(K\). The branch test of Section~\ref{s:tools} can be applied after every successful specialization. The infinitely many geometric classes proved in each case guarantee termination for any requested number of examples. Undoing the initial polynomial automorphism preserves the smooth affine curve and induces an isomorphism of the completions \cite[Tag 0BXZ]{Stacks}. This proves Theorem~\ref{thm:prescribe}, subject only to the explicit target computation for \(\mathbb Q\).

\section{Interpolation for a cyclic projection}\label{s:super}
We now prove Theorem~\ref{thm:obsinterpolation}. Keep the notation of Section~\ref{s:setup}. In this section \(B\) again denotes the target \(z^m=P(x)\). The relation \(m\alpha-sn=1\) implies \(\gcd(\alpha,n)=1\), allowing us both to vary the genus and to realize prescribed values in \(K^\times\).

\subsection{Degrees and values}\label{s:values}
First suppose a representation \(L=\alpha r+nu\) in the specified range has yet to be chosen. For the bound in the theorem let \(M=L-\alpha r_0-nu_0\ge(\alpha-1)(n-1)\). Take \(i\in[0,n-1]\) with \(\alpha i\equiv M\bmod n\). Then \(M-\alpha i\ge-(n-1)\) is a multiple of \(n\), hence nonnegative. Thus
\[
              r=r_0+i,\qquad u=u_0+(M-\alpha i)/n
\]
are admissible. For \(\alpha=1\) one can instead take \(r=L,\ u=0\). For any admissible representation, whether obtained this way or given initially, the integers \(d=sr+mu\) and \(L\) satisfy
\[
   d\ge r\ge r_0\ge2,\qquad
   r+nd=(1+ns)r+mnu=m(\alpha r+nu)=mL .
\]
This is the required compatibility between the degrees of the rational substitution and the new equation.

Choose squarefree coprime polynomials \(G,H\) of degrees \(r,u\) with rational root sets \(W,\varnothing\) respectively and with
\[
                         G(a)^\alpha H(a)^n=b_a\qquad(a\in S).
\]
For positive \(u\), fix integers \(i_0,j_0\) satisfying \(\alpha i_0+nj_0=1\). Write \(G=G_0\prod_{w\in W}(T-w)\) and prescribe \(G(a)=b_a^{i_0}\), \(H(a)=b_a^{j_0}\). More explicitly the required conditions are
\[
 G_0(a)=\frac{b_a^{i_0}}{\prod_{w\in W}(a-w)},\qquad
 H(a)=b_a^{j_0},\qquad
 G(a)^\alpha H(a)^n=b_a^{\alpha i_0+nj_0}=b_a.
\]
The empty product is \(1\). Disjointness of \(S,W\) and nonvanishing of \(b_a\) allow division and negative exponents. Lemma~\ref{lem:hilbert} constructs \(G_0,H\) as distinct irreducibles since both degrees are at least \(u_0\). Indeed \(\deg G_0=r-|W|\ge u_0\), and we forbid \(G_0\) when choosing \(H\). Each irreducible has degree at least two, so neither vanishes at a point of \(K\). Their separability and the distinct elements of \(W\) ensure the needed squarefreeness. When \(u=0\), necessarily \(\alpha=1\). Use \(H=1,\ G(a)=b_a\) and the same construction of \(G_0\). If \(S\) is empty the interpolation conditions are vacuous and Lemma~\ref{lem:hilbert} still applies.

Choose \(F\) of degree \(d\) coprime to \(D=G^sH^m\) with precisely \(S\) as its set of \(K\)-roots. If \(S\) is empty take an irreducible avoiding \(G_0,H\), possible since \(d\ge2\). Otherwise take the product of the linear factors at \(S\), repeating one factor until degree \(d\) is attained. This is possible because \(d\ge r\ge |S|\). The moving branch fibres only require coprimality of \(F,D\). Allowing \(F\) to have a multiple root is what permits \(d=|S|+1\).

\subsection{A specialization avoiding every unwanted target fibre}\label{s:avoid}
For \(c\in K^\times\) set
\begin{equation}\label{eq:obspoly}
             f_c=GD^n P(cF/D).
\end{equation}
Write \(p_n\) for the leading coefficient of \(P\) and \(\beta_1,\ldots,\beta_n\) for its distinct geometric roots, all nonzero since \(P(0)=1\). Clearing denominators gives the identities
\[
 f_c=p_n G\prod_{j=1}^n(cF-\beta_jD),\qquad
 [T^{mL}]f_c=
 \operatorname{lc}(G)\operatorname{lc}(D)^n
 P\left(c\frac{\operatorname{lc}(F)}{\operatorname{lc}(D)}\right).
\]
Here \([T^j]\) extracts a coefficient. The expression on the right is nonzero at \(c=0\), so outside finitely many parameters every moving factor has degree \(d\). For \(c\ne0\) a common root of two moving factors would annul \((\beta_i-\beta_j)D\) and then \(F\), contrary to coprimality. The same argument at any root of \(D\) excludes an intersection with \(G\).

If a moving factor had a multiple root \(t\), the equations \(cF(t)=\beta_jD(t)\) and \(cF'(t)=\beta_jD'(t)\) would imply
\[
 (F'D-FD')(t)=0,\qquad F(t)D(t)\ne0,\qquad c=\beta_jD(t)/F(t).
\]
The polynomial \(F'D-FD'\) is nonzero. Otherwise \(F\mid F'D\) and coprimality would force \(F\mid F'\), impossible in characteristic zero for \(\deg F=d\ge2\). Only finitely many \(t\) and hence finitely many \(c\) are excluded. This proof imposes no separability on \(F\). As \(G\) is squarefree, so is \(f_c\) outside the excluded values.

Since \(L\ge r\ge2\), equality \(L=2\) forces \(r=2,\alpha=1,u=0\). Then \(m=sn+1\ge3\). Thus \((m,L)\ne(2,2)\) and Lemma~\ref{lem:geometry} proves both the stated genus and the geometric gonality.

The identity \(GD^n=G^{m\alpha}H^{mn}\) gives the morphism
\[
               x=\frac{cF}{D},\qquad z=\frac{Y}{G^\alpha H^n}
\]
on \(D\ne0\). Indeed \(z^m=f_c/(GD^n)=P(cF/D)\). Write \(\pi\) for its extension to the completion by \cite[Tag 0BXZ]{Stacks}. The projection \(x\) on \(B\) has degree \(m\) by Eisenstein at a simple geometric root of \(P\). The relation of maps on the completions gives
\[
       m\deg\pi=\deg(x\circ\pi)=\deg((cF/D)\circ T)=dm .
\]
This proves \(\deg\pi=d\) and determines the projected image even where the formula for \(z\) has a denominator equal to zero.

For each nonzero finite abscissa \(x\) from \(B(K)\), the polynomial \(cF-xD\) is irreducible over \(K(c)\) of \(T\)-degree \(d\), by coprimality and linearity in \(c\). Lemma~\ref{lem:hilbert} gives infinitely many integral \(c\) retaining their degrees and irreducibility, avoiding all exceptional values. Consider any \(Q\in C(K)\). Its image under \(\pi\) belongs to \(B(K)\). There are four possibilities for \(T(Q)\).
\begin{enumerate}
\item At infinity, \(x(\pi Q)=c\operatorname{lc}(F)/\operatorname{lc}(D)\) is finite and nonzero. Equality with any such target abscissa would lower the degree of \(cF-xD\).
\item At a finite value \(t\in K\) with \(F(t)D(t)\ne0\), the same abscissa condition forces a \(K\)-root \(t\) of an irreducible polynomial of degree \(d\ge2\).
\item At a root of \(F\) the abscissa is \(a\in S\). As \(D(a)\ne0\), we have
\[
 f_c(a)=G(a)D(a)^nP(0)=\big(G(a)^\alpha H(a)^n\big)^m=b_a^m .
\]
The \(K\)-points above \(a\) are exactly \((a,\xi b_a)\) for \(\xi\in\mu_m(K)\).
\item A root of \(D\) in \(K\) belongs to \(W\), because \(H\) has no \(K\)-root and the only \(K\)-roots of \(G\) are in \(W\). At each such \(w\), \(G(w)=0\) and every moving factor equals \(cF(w)\ne0\). Hence \(w\) is a simple root of \(f_c\) and gives precisely \((w,0)\).
\end{enumerate}
The first two cases are impossible. The last two give exactly \(\mathcal P_m\), with no contribution if the corresponding set is empty.

As \(|c|\to\infty\), choose one root each from two distinct factors \(cF-\beta D\) converging to the same geometric root of \(F\). Two distinct fixed roots of \(G\) exist since \(r\ge2\), and neither equals that root of \(F\). These four branch points give a nonzero cross-ratio tending to zero. Section~\ref{s:tools} therefore proves infinitude even for a single multiple root of \(F\). All choices can be made by enumeration, factorization, squarefreeness tests and branch comparisons if the finite list \(B(K)\) is available. This finishes the proof of Theorem~\ref{thm:obsinterpolation}.

\subsection{Keeping the equation over the smaller field}\label{s:ext}
The same construction can control points over several prescribed extensions simultaneously. 

\begin{corollary}\label{c:extension}
Let \(M/K\) be a finite extension and let the data of Theorem~\ref{thm:obsinterpolation} be defined over \(K\). If \(B(M)\) is finite, the curves can be chosen over \(K\) so that simultaneously
\[
                         C(E)=\mathcal P_m(E)
                \qquad(K\subseteq E\subseteq M).
\]
In particular the first column of Theorem~\ref{cor:obsprescribed} gives this assertion without a rank assumption for any preassigned finite list of extensions.
\end{corollary}
\begin{proof}
Use the interpolation polynomials in the proof of Lemma~\ref{lem:hilbert} with coefficients in \(K\), choosing the parameters by Hilbert irreducibility over \(M\). The same primitive linear proof works over \(M\) because the coprime coefficients remain coprime over every extension. The chosen parameters are ordinary integers. Thus \(G_0,H\) when nonconstant, and \(F\) when \(S\) is empty, can be taken irreducible over \(M\) while defined over \(K\). The polynomials \(cF-xD\) for all nonzero finite abscissas from \(B(M)\) have the same property for a common integral \(c\). The preceding point proof gives precisely \(\mathcal P_m(M)\). Intersecting with \(E^2\) gives the claimed equality, as \(b_a\in K^\times\). For a list use its compositum as \(M\), and the genus at least two targets of Section~\ref{s:effective}. The construction is effective given \(B(M)\).
\end{proof}

\subsection{An optional local test}
For \(s\ge2\) the avoidance step has a useful direct certificate. Choose a finite place \(v\) where all nonzero finite target abscissas are units, the coefficients of \(F,G,H\) integral, and their leading coefficients and pairwise resultants units. These conditions exclude only finitely many places. Normalize \(v(K^\times)=\mathbb Z\) and take \(v(c)=1\), excluding exceptional values for degree and squarefreeness.

For integral \(T\) with \(D(T)\) a unit, any nonzero value of \(x\) has \(v(x)\ge1\). If \(D(T)\) is a nonzero nonunit, exactly one of \(G(T),H(T)\) has positive valuation, and \(F(T)\) is a unit. Hence \(v(x)=1-sv(G(T))<0\) or \(1-mv(H(T))<0\). The assertion on common reduction follows from the unit resultants, which forbid a common zero modulo the place. For \(v(T)<0\), the leading term of every polynomial dominates because its coefficient is a unit and the others are integral. Thus
\[
 v(x)=1+dv(T)-sr\,v(T)-mu\,v(T)=1,
\]
as also at infinity by the ratio of the leading coefficients. If \(D(T)=0\) the image has \(x=\infty\), already counted in the proof. Thus all unwanted abscissas are excluded. The condition \(s\ge2\) matters here, since \(s=v(G(T))=1\) would allow \(v(x)=0\).

\section{Finite targets over number fields}\label{s:effective}
To prove Theorem~\ref{cor:obsprescribed} we first choose targets that work over every number field. We then compute smaller targets explicitly over \(\mathbb Q\).

\begin{proof}[Proof of Theorem~\ref{cor:obsprescribed} over general \(K\)]
Take \(P=1+x^n\) with \(n\ge2\) coprime to \(m\). It has \(n\) simple geometric roots. At each such root the defining equation is Eisenstein, so the projection has degree \(m\) and ramification index \(m\). For a geometric point \(Q\) over infinity of index \(e_Q\) the pole equation gives
\[
      m\operatorname{ord}_Q(z)=-ne_Q,\qquad
      m\mid e_Q,\qquad \sum_{Q\mid\infty}e_Q=m.
\]
Thus there is exactly one such point, totally ramified and \(K\)-rational by Galois invariance. All remaining points are unramified, since there \(mz^{m-1}\ne0\). Riemann--Hurwitz \cite[Tag 0C1B]{Stacks} gives
\[
 2g(B)-2=-2m+(n+1)(m-1),\qquad
 g(B)=\frac{(m-1)(n-1)}{2}.
\]
The same computation works for every separable \(P\) of this degree. In particular the choices below all have \(g(B)\ge2\). Thus \(B(K)\) is finite by Faltings \cite{Faltings}.
\[
\begin{array}{c@{\qquad}cccc@{\qquad}l}
\toprule
 m& n &s &\alpha&g(B)&\text{Sufficient lower bound on }L\\
\midrule
 2 & 5 &1&3&2&3r_0+5u_0+8\\
 3 & 5 &1&2&4&2r_0+5u_0+4\\
 \ge4&m-1&1&1&(m-1)(m-2)/2&r_0\\
\bottomrule
\end{array}
\]
In the first two rows the last summand is \((\alpha-1)(n-1)\) from Theorem~\ref{thm:obsinterpolation}. The last row uses \(u=0\). For \(m=2\) subtracting one from the bound on \(L\) gives the first genus bound in Theorem~\ref{cor:obsprescribed}. Given any \(h\) pairs, the coordinate change of Section~\ref{s:scalar} sends them to \(h\) distinct points on \(Y=0\). Take \(S=\varnothing,\ |W|=h\), hence \(u_0=2\). This gives \(3h+8\cdot2+7=3h+23\). The inverse polynomial automorphism and its extension to smooth completions recover the original pairs, preserving the Weierstrass property.
\end{proof}

\subsection{The two elliptic lists}
The effective choices over \(\mathbb Q\) need only two small elliptic calculations and one classical generalized Fermat theorem. We include the calculations to remove any dependence on a rank database.

\begin{lemma}\label{lem:ell}
The rational points on \(z^2=x^3-x\) are \(O,(0,0),(\pm1,0)\). Those on \(z^2=x^3+1\) are \(O,(-1,0),(0,\pm1),(2,\pm3)\).
\end{lemma}
\begin{proof}
We use two-isogeny descent as in Silverman and Tate \cite[Chapter III]{ST}. For \(C\colon z^2=X^3+aX^2+bX\) with integral \(a,b\), \(b(a^2-4b)\ne0\), the isogenous curve \(C'\) has coefficients \(-2a,a^2-4b\). The descent map \(\gamma_C\) sends \(O\) to \(1\), \((0,0)\) to the square class of \(b\), and any other point to the class of \(X\). The rank \(r\) satisfies
\[
                2^{r+2}=|\gamma_C(C(\mathbb Q))|
                             \,|\gamma_{C'}(C'(\mathbb Q))|.
\]
For a prime not dividing \(b\), a positive valuation of \(X\) gives \(2v(z)=v(X)\), and for negative valuation \(2v(z)=3v(X)\). Hence only signed squarefree divisors of \(b\) need be considered, and likewise for \(C'\).

For the first curve \(a=0,b=-1\), the first image is \(\{1,-1\}\). The second curve is \(z^2=X^3+4X\), so the image is positive and contained in \(\{1,2\}\), with \(2\) supplied by \((2,4)\). This gives rank zero. At each of the good primes \(3,7\) the number of points is \(p+1\), since the values at \(x,-x\) are opposite and \(-1\) is nonsquare. Prime-to-\(p\) torsion injects on good reduction \cite[Chapter VII, Proposition 3.1]{Sil}. Applying this to each primary part gives order dividing four, attained by the displayed points.

For the second curve use \(X=x+1\), so \((a,b)=(-3,3)\) and the partner has \((6,-3)\). The quadratic \(X^2-3X+3=(X-3/2)^2+3/4\) is positive, so the first image lies in \(\{1,3\}\), both classes attained at \(O\) and \((0,0)\). The partner image contains \(-3\). Class \(-1\) there would give \(X=-M^2/H^2\) with coprime nonzero integers \(M,H\), hence
\[
             L^2=-M^4+6M^2H^2+3H^4,\qquad L=zH^3/M .
\]
Since \(L\) is rational and \(L^2\) integral, the reduced denominator of \(L\) is one. If \(3\nmid M\), then \(L^2\equiv-1\bmod 3\), impossible. Thus \(3\mid M\) and \(3\nmid H\). The first two terms on the right have \(3\)-adic valuations at least four and three, respectively, and the last has valuation one. This contradicts even valuation of a nonzero square. Thus \(-1\) is excluded, and so is \(3\) by multiplication with \(-3\). Again the rank is zero. At the good primes \(5,11\), cubing permutes the field since \(3\nmid p-1\). There are \(p+1\) points, counting one abscissa per ordinate and the point at infinity. Reduction bounds the order by six, already attained. In each reduction argument the primary part at either reduction prime is bounded using the other prime.
\end{proof}

\subsection{A target for every cyclic degree}\label{s:qtargets}
We use the preceding lists for the lowest degrees. In higher degrees consecutive exponents allow a reduction to a single family of primitive integer equations.

\begin{proof}[Proof of the effective column of Theorem~\ref{cor:obsprescribed}]
For \(m=2\), take \(n=3,\ P=1+x^3,\ s=1,\ \alpha=2\). The list comes from Lemma~\ref{lem:ell}. The bound for \(L=g+1\) is \(2r_0+3u_0+2\). For \(m\ge3\), take \(n=m-1,\ s=\alpha=1\). For \(m=3\), set \(P=1-x^2\), obtaining \(x^2=1+(-z)^3\). Applying the second list of Lemma~\ref{lem:ell} to \((-z,x)\) gives precisely \((x,z)=(0,1),(\pm1,0),(\pm3,-2)\) in the affine chart. For \(m=4\), take \(P=1+x^3\), giving \((z^2)^2=1+x^3\). The same list leaves only \(x=-1,0\) in the latter case, since neither \(3\) nor \(-3\) is a rational square. In both cases the point at infinity is unique by coprimality of the degrees and is therefore rational.

For \(m\ge5\), use \(P=1+x^{m-1}\). Write \(k\) for the odd member of \(\{m-1,m\}\), and \(\ell\) for the even one. Then \(k\ge5\). When \(k=m-1\), the equation is \(1+x^k=z^\ell\). When \(k=m\), it is \(z^k+(-1)^k=x^\ell\). Thus with both coordinates nonzero it has the form \(u^k+v^k=w^2\) with one of \(u,v\) equal to \(1\) or \(-1\). Write the other as \(A/N\) in lowest terms with \(N>0\). The numerator \(A^k+(\pm N)^k\) is coprime to \(N\), so \(N^k\) is the reduced denominator of \(w^2\). Each prime valuation of this denominator is even. Since \(k\) is odd, \(N=D^2\) for a positive integer \(D\) and \(w=C/D^k\) in lowest terms. Clearing the denominator gives
\[
                     A^k+(\pm D^2)^k=C^2
\]
with \(C\ne0\) and \(\gcd(A,D)=1\). A prime dividing \(C\) and either summand would divide both summands, so the three bases are pairwise coprime. This primitive solution cannot have all bases units since the left side would be even. Darmon and Merel \cite[Main Theorem, part 2]{DM} exclude it. Thus only \(x=0\), the rational roots of \(x^{m-1}=-1\), and infinity can contribute. At \(x=0\) the ordinates are \(\mu_m(\mathbb Q)\), and at a root of \(-1\) the ordinate is zero. These finite lists complete the proof.
\end{proof}

If the original abscissas are fixed and there are at most two points above each, let \(S\) index pairs and \(W\) singletons. Interpolate \(J\) taking the midpoint of each pair and the unique ordinate of each singleton. Let \(b_a\) be half the difference at each pair. Translating by \(J\) in Theorem~\ref{cor:obsprescribed} realizes the prescribed set by \((V-J(T))^2=f(T)\) without changing the projection. Here precisely the singleton fibres give rational Weierstrass points. This differs from the freely chosen projection in Theorem~\ref{thm:prescribe}.

\section{Prescribing the full Weierstrass locus}\label{s:sharp}
Here the projection can move. We first construct the branch set and control its Jacobian. The key to allowing different numbers of rational roots is a comparison of fixed spaces for the isogenous modules in Smith's criterion. We give details, since a result for polynomials with full symmetric Galois group would not cover our choices.

\subsection{Choosing the branch points}
We first state the additional control available for nonempty loci. A finite \(G\)-set is a finite set with an action of a group \(G\). It is faithful if only the identity fixes every element.

For a finite-dimensional \(\mathbb F_2[G]\)-module \(U\), a stable subspace \(T\) and \(\gamma\in G\), write
\[
 \begin{gathered}
 a_\gamma=\dim T^\gamma,\qquad b_\gamma=\dim(U/T)^\gamma,\qquad
 m_\gamma=\min(a_\gamma,b_\gamma),\\
 e_\gamma=a_\gamma+b_\gamma-\dim U^\gamma .
 \end{gathered}
\]
Here \(e_\gamma\) counts the dimensions lost when lifting fixed vectors across \(U\to U/T\). We use the following finite condition on \(U\).
\begin{equation}\label{eq:comparison}
 \sum_{\gamma\in G}m_\gamma\ \ge\ 2\sum_{\gamma\in G}e_\gamma
 \qquad\text{for every stable }T\subseteq U .
\end{equation}

\begin{theorem}\label{t:orbits}
Let \(M/K\) be a finite Galois extension with group \(G\) and let \(\Omega\) be a faithful finite \(G\)-set. Suppose
\[
 |\Omega|=2g+1,\quad g\ge2,\qquad
 V=\ker\left(\mathbb F_2^\Omega\xrightarrow{\sum}\mathbb F_2\right)
 \ \text{satisfies \eqref{eq:comparison}}.
\]
One can prescribe the branch set in Theorem~\ref{thm:sharp} to be isomorphic as a Galois set to \(\Omega\) together with one additional fixed point, with
\[
          h=1+|\Omega^G|.
\]
The splitting field is then \(M\). All conclusions for \(h>0\), including density and the Jacobian conditions, hold with these choices fixed.
\end{theorem}

\begin{lemma}\label{l:sum}
Condition \eqref{eq:comparison} holds for semisimple modules and for any module whose action factors through a quotient \(H\times A\) with \(H\) of odd order and \(|A|\le2\). It is preserved by finite direct sums.
\end{lemma}
\begin{proof}
A fixed class in \(U/T\) maps by \(\bar u\mapsto[(\gamma-1)u]\) into \(T/(\gamma-1)T\), independently of the lift. The kernel consists of classes admitting a fixed lift. Thus the rank is \(e_\gamma\) and is at most \(m_\gamma\), since \(\dim T/(\gamma-1)T=a_\gamma\). A stable complement to \(T\) gives \(e_\gamma=0\) for every \(\gamma\). For an element of odd order one obtains the same vanishing by summing the translates of a lift over its cyclic subgroup.

Passing to a quotient through which the action factors divides both sums by the size of the kernel. For \(H\times A\) with \(|A|=2\) let \(\tau\) generate \(A\). Pair each \(\gamma\in H\) with \(\gamma\tau\). The former is a power of the latter, so \(m_\gamma\ge m_{\gamma\tau}\). Thus \(m_\gamma+m_{\gamma\tau}\ge2e_{\gamma\tau}=2(e_\gamma+e_{\gamma\tau})\).

For \(U=U_1\oplus U_2\), take an arbitrary stable \(T\), put \(T_1=T\cap U_1\), \(T_2=\operatorname{pr}_2 T\), and use subscripts \(1,2\) for the two comparisons at a fixed \(\gamma\). The exact sequences
\[
 0\to T_1\to T\to T_2\to0,\qquad
 0\to U_1/T_1\to U/T\to U_2/T_2\to0
\]
give \(a=a_1+a_2-f,\ b=b_1+b_2-h\) for some \(f,h\ge0\). Consequently \(e=e_1+e_2-f-h\) and
\[
 m\ge m_1+m_2-f-h,\qquad
 m-2e\ge(m_1-2e_1)+(m_2-2e_2)+f+h ,
\]
where \(m\) in this display denotes the smaller fixed dimension. Sum over \(\gamma\) and induct. No decomposition of \(T\) as a direct sum was assumed.
\end{proof}

For example, \(\Omega\) may consist of arbitrary fixed points, pairs from different quadratic fields and odd orbits of size \(r\ge3\) with full symmetric action on each. Indeed, select one odd orbit. Its constant vector has coordinate sum one, so the kernel of the total sum is isomorphic to the sum of its own kernel and the full permutation modules of the other orbits. The isomorphism corrects the total sum by adding that constant vector if needed. For an odd orbit with full symmetric action the permutation module splits into constants and a simple kernel. A nonzero vector in the kernel has two unequal coordinates, and adding its translate by their transposition produces a pair vector. All pair vectors then occur and span the kernel. Each quadratic orbit factors through a group of order two. Lemma~\ref{l:sum} applies even when there are relations among the orbit fields.

We now prove Theorems~\ref{thm:sharp} and~\ref{t:orbits} together. For the cardinality problem alone we specify the following special action.
Take \(g\ge2\) or the auxiliary case \((g,h)=(1,4)\). Put \(n=2g+1\) and take \(1\le h\le n+1\), excluding \(h=n\). Write \(n+1-h=2a+3b\) with \(a\ge0,\ b\in\{0,1\}\). We shall use a monic polynomial
\[
       p(X)=\prod_{i=1}^{n}(X-\theta_i)\in\mathcal O_K[X]
\]
with \(h-1\) simple rational roots, \(a\) conjugate pairs in a single quadratic extension and \(b\) conjugate triples in a cyclic cubic extension. Its splitting field \(M\) is cyclic of order dividing six, so Lemma~\ref{l:sum} gives \eqref{eq:comparison}. To obtain the auxiliary extensions, take the degree two and three subfields of cyclotomic fields of distinct prime conductors congruent to \(1\) modulo six and unramified in \(K\). Such primes exist, for instance by Chebotarev applied to \(K^{\rm gal}(\mu_6)\). Total ramification at the conductor ensures that the degrees persist over \(K\), and coprimality gives disjointness.

For Theorem~\ref{t:orbits} instead take the given \(M\) and choose one representative of each orbit in \(\Omega\). For a stabilizer \(U\subset G\), use one integral variable in \(M^U\) and all its \([G:U]\) conjugates, indexed by the cosets of \(U\). In either construction the product of all the resulting linear factors is the polynomial \(p\) above. Faithfulness makes its splitting field \(M\) as soon as all the labels are distinct.

For every unordered pair of labels \(i,j\) choose a different odd prime of \(K\) splitting completely in \(M\) by Chebotarev, of norm greater than \(n\). At a chosen prime above it impose
\begin{equation}\label{eq:collision}
 v(\theta_i-\theta_j)=1,\qquad
 v(\theta_k-\theta_l)=0\quad(\{k,l\}\ne\{i,j\},\ k\ne l).
\end{equation}
Use distinct residues except at \(i,j\), and separate that pair modulo the square of the prime. In each orbit the conjugate coordinates are independent modulo this square: the pullbacks of the chosen prime under the distinct embeddings of its field are distinct. This also holds for a nonnormal \(M^U\), since the decomposition group in \(M/K\) is trivial. Thus ordinary Chinese remaindering on one representative of each orbit imposes all the conditions at once. In particular the labels are distinct, so no orbit shrinks.

These choices give infinitely many geometric classes of branch sets including \(\infty\). Indeed the free integral variables range over translates of full lattices in the corresponding number fields. In a \(K\)-basis of each field those translates contain a translate of a product of infinite arithmetic progressions. They are therefore Zariski dense by induction on the number of variables. After base extension the map from the basis coefficients to the conjugate coordinates is invertible by separability. The map to unordered branch configurations modulo projectivities is dominant, since any chosen geometric branch point can be moved to infinity. This proves density in that space. The cross-ratio of \(\infty\) and any three distinct labels is a nonconstant rational function on this parameter space. Finitely many values would force a nonzero polynomial to vanish on a dense set. This proves the claim.

\subsection{The action on four-torsion}
Let \(J_0\) be the Jacobian of \(y^2=p(X)\), let \(O\) be the point at infinity and put \(D_i=[(\theta_i,0)-O]\). Use the model
\[
 V=J_0[2]=\{z\in\mathbb F_2^n:\textstyle\sum z_i=0\},
 \qquad D_i=\mathbf 1+e_i ,
\]
where \(e_i\) is the \(i\)-th coordinate vector and \(\mathbf1\) is the vector of ones. The pairing is the dot product in additive notation, as in \cite[Section 2.1]{KM} after passage to \(M\). The sole relation among the \(D_i\) is their sum, and the model is equivariant over \(K\). The action on \(V\) is faithful for permutations of the roots. Write \(N=J_0[2^\infty]\).

\begin{lemma}\label{l:kernel}
On the kernel of the action on \(V\), the matrices on \(J_0[4]\) include every \(1+2B\) with \(B\) self-adjoint for the pairing on \(V\). Equivalently the maps \(v\mapsto(\sigma-1)\widetilde v\), \(2\widetilde v=v\), include all such \(B\).
\end{lemma}
\begin{proof}
At the place in \eqref{eq:collision}, inertia fixes the roots. The Kummer class of \(D_i\) has coordinates \(\theta_i-\theta_k\) for \(k\ne i\), with the product of those coordinates at \(i\), by \cite[Lemma 2.1]{KM}. In odd residue characteristic inertia acts trivially on square roots of units. Choose an inertia element changing the sign of a square root of a uniformizer. Its connecting map sends \(D_i,D_j\) to \(e_i+e_j\) and every other \(D_k\) to zero. Thus the resulting map is
\[
 B_{ij}(z)=(z_i+z_j)(e_i+e_j).
\]
Products of elements acting trivially modulo two add the corresponding matrices modulo four. In a basis \(w_i=e_i+e_n\), \(i<n\), the symmetric tensors \(w_i\otimes w_i\) and \((w_i+w_j)\otimes(w_i+w_j)\) span all symmetric matrices: subtract the two diagonal terms to get the symmetric off-diagonal term. Via the nondegenerate pairing these tensors give precisely the maps \(B_{in},B_{ij}\), proving the assertion.
\end{proof}

\subsection{A fixed-space comparison}
We use Smith's notation for quadratic twists in \cite[Definitions 2.7, 2.9 and 4.1]{SmithII}. For a stable subspace \(T\subset V\), put \(V_T=(N/T)[2]\). Let \(\Gamma\) be the finite image on \(J_0[4]\). All modules under consideration factor through this group.
\begin{lemma}\label{l:favored}
Assume \(g\ge2\), or \(g=1\) with all roots rational. For every nonzero proper stable \(T\) one has
\[
 \sum_{\sigma\in\Gamma}\dim V^\sigma
      >\sum_{\sigma\in\Gamma}\dim V_T^\sigma .
\]
Consequently \(N\) is potentially favored and uncofavored in the sense of Smith.
\end{lemma}
\begin{proof}
Write \(Q=V/T\). The exact sequence
\[
 0\longrightarrow Q\longrightarrow V_T\xrightarrow{2} T\longrightarrow0
\]
follows by taking halves in \(J_0[4]\). Fix a permutation \(\gamma\) in the image on \(V\), set \(a_\gamma=\dim T^\gamma,\ b_\gamma=\dim Q^\gamma\), and write \(Q_\gamma=Q/(\gamma-1)Q\). For a lift \(\sigma\), the obstruction to lifting \(t\in T^\gamma\) to a fixed point is the map
\[
 D_\sigma:T^\gamma\to Q_\gamma,\qquad
 t\longmapsto[(\sigma-1)\widetilde t].
\]
Changing the half adds a multiple of \(\gamma-1\) in \(Q\). A zero class means that correction by an element of \(Q\) gives a fixed lift. Thus
\(
 \dim V_T^\sigma=a_\gamma+b_\gamma-\operatorname{rank}D_\sigma.
\)

Average over the lifts of \(\gamma\). Right multiplication by \(1+2B\) adds \([Bt]\) to \(D_\sigma(t)\) because \(\gamma\) acts trivially on the coinvariants. For nonzero \(t\), the values \(Bt\) range over all \(V\): a symmetric bilinear form can have any prescribed row at the first vector of a basis beginning with \(t\). Lemma~\ref{l:kernel} and translation invariance give uniform distribution in \(Q_\gamma\), of dimension \(b_\gamma\). Hence
\[
 \mathbb E|\ker D_\sigma|
    =1+(2^{a_\gamma}-1)2^{-b_\gamma}.
\]
The transpose has the same property with dimensions exchanged. Indeed a nonzero functional on \(Q_\gamma\) pulls back to pairing with a nonzero vector of \(V\), and self-adjointness moves \(B\) to that vector. Put \(m_\gamma=\min(a_\gamma,b_\gamma)\). For \(m_\gamma\ge2\) apply concavity of \(\log_2\) on the smaller side to get
\[
 \mathbb E\operatorname{rank}D_\sigma
   >m_\gamma-1\ge m_\gamma/2,
\]
since the expected kernel size there is strictly less than two. For \(m_\gamma=1\) the mean rank is \(1-2^{-\max(a_\gamma,b_\gamma)}\ge1/2\). The bound by \(m_\gamma/2\) holds also for \(m_\gamma=0\).

Each element of \(G\) has the same number of lifts to \(\Gamma\). As \(\dim V^\sigma=\dim V^\gamma\), the difference of the two sums in the lemma, divided by \(|\ker(\Gamma\to G)|\), is
\[
 \sum_{\gamma\in G}\bigl(\mathbb E_{\sigma\mid\gamma}\operatorname{rank}D_\sigma-e_\gamma\bigr)
 \ \ge\ \sum_{\gamma\in G}(m_\gamma/2-e_\gamma)\ \ge\ 0
\]
by \eqref{eq:comparison}. For the identity the bound by half is strict when \(2g\ge4\), since both dimensions are positive and sum to \(2g\). For \(g=1\) we use only the fully split case below, for which \(e_1=0\) and the expected rank is positive. This proves strictness. Since \(K(\mu_2)=K\), the group in \cite[Definition 4.1]{SmithII} can be taken to be \(\Gamma\). The constant weight one works for every \(T\), with equality for \(0,V\). Strict inequality for every other \(T\) also excludes every further cofavored submodule.
\end{proof}

\subsection{Selecting the twist}
In what follows take \(g\ge2\), or \(g=1\) with all roots rational.
\begin{proposition}\label{p:twist}
Infinitely many square classes \(d\in K^\times/K^{\times2}\) give twists \(C_d:y^2=d p(X)\) with Jacobian \(J_d\) satisfying
\[
 J_d(K)=J_d[2](K),\qquad
 \dim_{\mathbb F_2}\operatorname{Sel}_2(J_d/K)=\dim_{\mathbb F_2} V^{G_K},
 \qquad G_K=\operatorname{Gal}(\overline K/K).
\]
\end{proposition}
\begin{proof}
We check the alternating case of \cite[Case 2.13, Theorem 2.14]{SmithII}. We take \(N=J_0[2^\infty]\) with the Bloch--Kato conditions of the Jacobian, as in \cite[Section 3]{SmithII}. The principal polarization supplies the alternating structure \cite[Example 4.13]{SmithI}. The rational divisor \((g-1)O\) is a theta characteristic, since \(dX/y\) has divisor \((2g-2)O\); in particular the associated symmetric theta line bundle is rational. Lemma~\ref{l:favored} verifies the two conditions on favored twists. An automorphism commuting with the connecting maps commutes in particular with each \(B_{ij}\) of Lemma~\ref{l:kernel}. It therefore preserves each image line \(\langle e_i+e_j\rangle\), hence fixes its nonzero vector. These span \(V\). Finally, a universal Selmer class restricts trivially to every procyclic subgroup by \cite[Definition 2.10]{SmithII}. A representative cocycle vanishes on \(G_M\), since the action there is trivial. It descends to a cocycle \(c:G\to V\). We give a direct argument for any permutation group here. If \(\eta\) fixes a label \(i\), cyclic triviality gives \(c(\eta)\in(\eta-1)V\), so \(c(\eta)_i=0\). Choose one \(i\) per orbit and put
\[
 u_{\gamma i}=c(\gamma)_{\gamma i}.
\]
Replacing \(\gamma\) by \(\gamma\eta\) leaves the coordinate unchanged by the cocycle identity. The same identity applied to \(\sigma\gamma\) gives \(u_{\sigma\gamma i}=c(\sigma)_{\sigma\gamma i}+u_{\gamma i}\). Hence \(c(\sigma)=u+\sigma u\). Adding the constant vector to \(u\) if necessary puts it in \(V\), since \(n\) is odd, without changing the coboundary. This excludes nonzero universal classes.

We explain why even reduced Selmer dimension occurs. At one of our odd places \(v\) all roots are local and \eqref{eq:collision} is exactly the multiplicative condition of \cite[Definition 2.2]{KM}. For the nontrivial unramified quadratic character the two local Kummer images intersect in codimension one by \cite[Lemma 2.16]{KM}, applied over \(M\) at a prime over \(v\), where \(M_w=K_v\). In Morgan's parity formula \cite[Theorem 10.13, Examples 10.16--10.17 and Lemma 10.8]{Morgan} the local sign is the product of the discriminant character and \((-1)\) to this codimension. The discriminant is a local square since all roots are local. Consequently this sign is negative, whereas the trivial character gives positive sign. Its average has absolute value strictly below one. Every other local average has absolute value at most one, so both parities of the ordinary two-Selmer dimension occur. Here \(v\) is a bad place, by the nontrivial inertia action on four-torsion.

No twist has a rational point of order four on its Jacobian. Indeed a half of a nonzero fixed \(t\in V\) would imply \(Bt\in\langle t\rangle\) for every matrix from Lemma~\ref{l:kernel}, since twisting changes the action by a sign. This contradicts the full range of \(Bt\). The reduced dimension in Smith's convention is therefore the ordinary dimension minus \(\dim V^{G_K}\), since the connecting map on rational two-torsion is injective. Choose a global twist of even reduced dimension and fix its local characters at the archimedean, dyadic and bad places, enlarging this finite set as required in \cite[Section 2]{SmithII}. The parity character is the sign of the root permutation. Indeed the fixed dimension of the permutation module is its number of cycles, and deleting the constant summand subtracts one. Since \(n\) is odd this gives the sign modulo two. Thus we are in the parity-invariant subcase with even parity.

By \cite[Proposition 8.11]{SmithII} the favored family for these local characters has positive density in the ordering of that paper. The all-zero sequence in \cite[Theorem 2.14]{SmithII} has limiting probability
\[
                  \prod_{j\ge1}(1-2^{1-2j})>0
\]
by the formula in Case 2.13 (all later transitions from zero have probability one). In particular infinitely many distinct twists have reduced dimension zero. The Kummer injection of \(J_d(K)/2J_d(K)\) into the two-Selmer group now forces rank zero.

Only finitely many twists can acquire nontrivial odd torsion. Take two good places of \(J_0\) of distinct residue characteristics, with residue fields \(k_1,k_2\). Over any extension of degree at most two their residue fields embed in the respective quadratic extensions \(k_i^{(2)}\). Prime-to-residue-characteristic torsion injects on reduction, since the kernel is a pro-\(p\) group in residue characteristic \(p\) (successive formal group quotients are additive groups over the residue field). Thus the torsion exponent divides the fixed product
\[
        \#J_0(k_1^{(2)})\,\#J_0(k_2^{(2)}).
\]
Under the twisting isomorphism each rational torsion point maps into this finite geometric torsion group, as the isomorphism is defined over a quadratic extension. A nonzero point of odd order determines its twisting character uniquely, since its two signs are distinct. Removing finitely many classes proves the proposition. This argument also gives a terminating search: compute two-Selmer groups \cite[Section 1.1]{SmithI} until the displayed dimension is attained and test for odd torsion by the finite multiplication equations for the odd part of the product. These are finite algebraic calculations on the Jacobian, using reduced divisor classes in the odd-degree model \cite{Stoll}. The test is repeated if necessary, enumerating square classes without repetition.
\end{proof}

\subsection{Completion of the sharp construction}\label{s:complete}
For \(g\ge2\), every \(P\in C_d(K)\) for the chosen twists of Proposition~\ref{p:twist} satisfies \(2[P-O]=0\). Since the hyperelliptic involution acts by negation and the Abel map is injective, \(P\) must be a branch point. Here \(P+\iota P\sim 2O\) by the projection and two distinct equivalent points would give a function of degree one. Thus the rational points are precisely \(O\) and the \(h-1\) rational finite branch points. Over \(M\), all our pair collisions give the hypotheses of \cite[Lemma 2.6]{KM}, so the geometric endomorphism ring of the Jacobian is \(\mathbb Z\), unchanged under twisting.

Choose \(c\in K\) outside the finite roots of \(p\). With \(T=(X-c)^{-1}\) and \(Y=yT^{g+1}\), the polynomial becomes
\[
                   dT\prod_i(1+(c-\theta_i)T).
\]
It is squarefree of degree \(2g+2\), with \(O\) now at \(T=0\), and there is no rational point at infinity. Given any \(h\) prescribed pairs, first use the polynomial change in Section~\ref{s:scalar} to put them on a horizontal line with distinct abscissas \(u_i\). To send \((u_i,0)\) to the new rational branch points \((t_i,0)\), first add an interpolant taking distinct values \(v_i\) at \(u_i\) to the ordinate. Then add an interpolant taking \(t_i-u_i\) at \(v_i\) to the abscissa. Finally subtract an interpolant taking \(v_i\) at \(t_i\) from the ordinate. Each step is a polynomial automorphism. This change may depend on the curve. Twisting and these changes preserve the geometric branch configuration and the Galois action. All congruences can be solved effectively, and distinct projective branch configurations can be recognized by comparing the unique projectivities taking three ordered points to three ordered points. This proves Theorem~\ref{t:orbits} and the nonempty existence assertion of Theorem~\ref{thm:sharp}.

For \(h=0\) take a monic integral polynomial of degree \(2g+2\) irreducible modulo a fixed odd prime, and multiply it by an element of valuation one there. Its value at any integral local argument has odd valuation, and the same holds at a nonintegral argument by dominance of the leading term. The leading coefficient is nonsquare as well. Thus the curve has no point even over that completion.

At two further primes of norm greater than \(N=2g+2\), prescribe squarefree reductions of the monic polynomial with factor degrees
\[
                  (1,N-1),\qquad (2,1,\ldots,1).
\]
Such factorizations exist over the residue fields and all three congruences hold simultaneously by Chinese remaindering. At each prime the roots lift over the unramified extension splitting the reduction, so Frobenius permutes them with cycle lengths the factor degrees. The Galois group is transitive by the first irreducible reduction. It contains an \((N-1)\)-cycle, so a point stabilizer is transitive on the other points. By double transitivity, the conjugates of the transposition from the last reduction include all transpositions. Thus the group is the full symmetric group. Zarhin's theorem \cite[Theorem 2.1]{Zarhin} applies in characteristic zero and degree \(N\ge6\), giving geometric endomorphism ring \(\mathbb Z\), unchanged by the scalar twist. Varying the coefficients in their residue classes gives a Zariski dense family, so infinitely many geometric classes occur by the same cross-ratio argument (the coefficient map from ordered roots is finite and surjective). Conversely there are exactly \(2g+2\) geometric branch points by Riemann--Hurwitz. If \(2g+1\) branch points are rational, the sole remaining geometric branch point is Galois fixed. This proves Theorem~\ref{thm:sharp}.

For \(g=1\) use the split choice \(h=4\). Proposition~\ref{p:twist} gives a split elliptic curve with exactly its four rational two-torsion points. An affine change of abscissa puts it in the form \(E_{\delta,\lambda}\). This target can be found effectively: enumerate the split cubics satisfying the three prescribed collisions and their twists, compute two-Selmer groups by descent \cite[Section 1.1]{SmithI}, and retain candidates of dimension two. The torsion is computable by prime-to-residue-characteristic injection at two different good residue characteristics \cite[Chapter VII, Proposition 3.1]{Sil} and finite division equations. Stop when the torsion test gives precisely four points. The search terminates by the proposition. This removes the need to supply a target in Theorem~\ref{thm:prescribe} over any number field.

\section{All extensions of bounded degree}\label{s:bounded}
The infinite collection of fields in \eqref{eq:allfields} prevents us from taking their compositum in Corollary~\ref{c:extension}. We instead take the compositum of the fields of the target abscissas. To prove its finiteness we must consider points whose ordinate increases the degree of the abscissa.

\subsection{The degree of the ordinate}
Throughout the proof of sufficiency let \(1\le D<m\) and take \(j,n\) as in Theorem~\ref{t:degree}. Then \(1\le j\le3\), \(n\ge2\), and \(\gcd(m,n)=1\). For \(m=2\) we have \(n=5\), and \(j=1\) requires \(m\ge4\). For positive integers \(a,b\) with \(ab\le D\), put \(\ell=\gcd(m,b)\), \(k=m/\ell\). In particular \(k\ge2\). We shall use the exact maximum
\begin{equation}\label{eq:worst}
 \max_{ab\le D}\frac{2ak}{k-1}
 =\frac{2Dm}{m-1}<jm=n+1 .
\end{equation}
Indeed \(b(m-\ell)\ge b(m-b)=m-1+(b-1)(m-b-1)\ge m-1\), so \(2am/(m-\ell)\le2Dm/(m-1)\). Equality holds at \(a=D,b=1\). Strictness on the right follows from the floor in the definition of \(j\).

\begin{lemma}\label{l:targets}
Let \(B\) be the smooth model of \(z^m=1+x^n\). The set
\[
 \mathcal B_D(M)=\{P\in B(\overline K):[M(P):M]\le D\}
\]
is finite.
\end{lemma}
\begin{proof}
The point at infinity is unique by Section~\ref{s:effective}. The points with \(xz=0\) form a finite set. Enlarge the base temporarily to \(M'=M(\mu_m)\). Every remaining point has
\[
 a=[M'(x):M'],\qquad b=[M'(x,z):M'(x)],\qquad ab\le D
\]
by base change. The second extension is Galois, since all roots of \(Z^m-z^m\) belong to it. Its Galois group embeds by \(\sigma\mapsto \sigma(z)/z\) into \(\mu_m\). Thus \(b\mid m\), \(z^b\in M'(x)\), and \(k=m/b\). The point \((x,z^b)\) on the smooth model \(B_k\) of \(y^k=1+x^n\) has residue field generated by \(x\) alone.

For a fixed \(a,b\), the projection to \(x\) has degree \(k\) and the genus is \((k-1)(n-1)/2\), by the computation of Section~\ref{s:effective} since \(k\mid m\). Consequently
\[
 g(B_k)-1-(a-1)k=\frac{(k-1)(n+1)-2ak}{2}>0
\]
by \eqref{eq:worst}. For a degree \(k\) morphism from a smooth projective geometrically integral curve to the line, this strict inequality gives finiteness of closed points of degree at most \(a\) whose image generates the same residue field. This is Vojta's result \cite[Corollary 0.3]{Voj}, also a case of Song--Tucker \cite[Proposition 2.3]{Song}, in the form recalled by Derickx \cite[Theorem 2.1]{Der}. Apply it over \(M'\). Each closed point has finitely many geometric conjugates and each ordinate at most \(b\) lifts. There are only finitely many \(a,b\). This proves the claim over the original field.
\end{proof}

\subsection{Simultaneous specialization}
\begin{proof}[Proof of Theorem~\ref{t:degree}, apart from effectivity]
If \(m\le D\), take a finite \(t\in K\) outside \(S,W\) and the roots of \(f\). For any \(y\) with \(y^m=f(t)\) we have \([M(y):M]\le m\). Thus the smooth point \((t,y)\) contradicts \eqref{eq:allfields} for \(E=K(y)\). This argument works for infinitely many \(t\).

Now let \(m>D\). Let \(R/M\) be generated by all finite abscissas of \(\mathcal B_D(M)\), a finite extension by Lemma~\ref{l:targets}. Apply the construction of Section~\ref{s:super} with \(P=1+x^n\), \(s=1\), \(\alpha=j\), writing \(\mathcal D=GH^m\) for the denominator to distinguish it from the degree bound. If \(j=1\), take \(u=0,r=L\). Otherwise write \(L=jr+nu\) with \(r\ge r_D,u\ge u_D\), which is possible by the coprimality argument in Section~\ref{s:values} since \(n=jm-1\). In either case put \(d=r+mu>D\).

Take coefficients in \(K\) and use Lemma~\ref{lem:hilbert} over \(R\) as in Corollary~\ref{c:extension}. Thus \(G_0,H\) when nonconstant, and \(F\) when \(S\) is empty, are irreducible over \(R\), each of degree greater than \(D\). When \(S\ne\varnothing\), the entire geometric zero set of \(F\) is \(S\). Choose the integer \(c\ne0\) so that all polynomials
\[
 cF-x\mathcal D,\qquad x\ne0,\infty\ \text{from }\mathcal B_D(M),
\]
are irreducible of degree \(d\) over \(R\). Exclude the finitely many degree drops and multiple roots from Section~\ref{s:avoid}. Then \(f_c=G(\mathcal D^n+c^n F^n)\) has the required degree and is squarefree. The geometric argument of that section, including branch variation for infinitely many integral \(c\), applies unchanged.

For \(Q\in C(E)\) as in \eqref{eq:allfields}, its image under \(\pi\) belongs to \(\mathcal B_D(M)\). At \(T=\infty\) the projected value \(x=c\operatorname{lc}(F)/\operatorname{lc}(\mathcal D)\) is finite and nonzero, which would cancel the leading term of the corresponding polynomial. For finite \(t=T(Q)\),
\[
              [R(t):R]\le[ME:M]\le D .
\]
Thus \(t\) is a root of none of the irreducible polynomials of degree greater than \(D\) just listed. If \(F(t)\mathcal D(t)\ne0\), the formula for \(x\) contradicts this exclusion. If \(\mathcal D(t)=0\), only \(t\in W\) is possible and \(Y=0\). If \(F(t)=0\), we have \(t\in S\) and \(f_c(t)=b_t^m\). Conversely every point in \(\mathcal P_m(E)\) satisfies the equation. This proves \eqref{eq:allfields} simultaneously.
\end{proof}

For example, \(D=2,m=3\) gives \(j=3,n=8\). For empty data, \(r_D=u_D=3\) and every \(L\ge47\) works. The resulting curves have gonality three and genus \(3L-2\), and have no points over any quadratic extension of \(M\). A second example is \(D=2,m=6\), where \(j=1\). For \(W=\varnothing,\ S=\{0\},\ b_0=1\) one may take every \(L\ge3\). Over each such extension \(E\) the complete set is \(\{0\}\times\mu_6(E)\).

\subsection{Prescribing closed points}
\begin{proof}[Proof of Theorem~\ref{t:closed}]
Choose \(\rho\in K\) so that \(T=U+\rho V\) separates the points of \(\mathcal A\), excluding at most one scalar for each pair. Denote their abscissas by \(a\) and the corresponding ordinates by \(v_a\). The set of abscissas is Galois-stable and \(v_{\sigma a}=\sigma v_a\). In particular \(v_a\in K(a)\). The interpolant \(J\) with \(J(a)=v_a\) of degree less than \(h\) is defined over \(K\) by uniqueness. Use \(J=0\) for empty data.

In the proof of Theorem~\ref{t:degree}, enlarge \(R\) by all these abscissas. Put \(S=\varnothing\), take \(W\) to be the set of abscissas and use \(Y=V-J(T)\). The only change is that individual members of \(W\) may lie outside \(K\). Their product polynomial \(\prod_{w\in W}(T-w)\) lies in \(K[T]\), and the auxiliary irreducibles over \(R\) have degree greater than \(D\), so none meets \(W\). The same specialization therefore makes the only \(E\)-points in the new coordinates \((a,0)\) for \(a\in W\cap E\). Each is totally ramified since the corresponding root is simple. Returning to \((U,V)\) gives exactly \((a-\rho v_a,v_a)\) for these \(a\), as required.

For the linear alternative take \(Y=V\), let \(W\) consist of the abscissas with zero ordinate and put all others in \(S\). Now \(j=1,\ n=m-1,\ r=d=L,\ u=0\). Use the same enlarged \(R\). Write
\[
 G=G_0\prod_{w\in W}(T-w),\qquad F=F_0\prod_{a\in S}(T-a).
\]
Choose \(G_0\) irreducible over \(R\) of degree \(L-|W|\) with values \(v_a/\prod_{w\in W}(a-w)\) on \(S\). This degree is at least \(|S|+D+1\). In Lemma~\ref{lem:hilbert} the interpolant and the product over \(S\) have coefficients in \(K\) by equivariance, and the auxiliary \(\eta\) can be chosen in \(K\). Integer specialization over \(R\) therefore gives \(G_0\in K[T]\). Take \(F_0\in K[T]\) irreducible over \(R\) of degree \(L-|S|\ge D+1\), avoiding \(G_0\). These choices give coprime \(F,G\), since \(S,W\subset R\) and the two irreducibles have no roots there. Specialization excludes all remaining abscissas as before. At \(a\in S\cap E\) the fibre is \(Y^m=v_a^m\). But \([E:\mathbb Q]\le D[M:\mathbb Q]<m-1\), whereas a nontrivial \(m\)-th root of unity has degree \(m-1\) for prime \(m\). Thus only \(v_a\) occurs. Both constructions require the same target list, computed below under Hypothesis~\ref{h:abc}.
\end{proof}

\subsection{An explicit list under a number-field inequality}
Let \(F_0\) be a number field, \(q=[F_0:\mathbb Q]\), \(h\) the absolute logarithmic Weil height with maximum norms, and \(\delta_{F_0}=q^{-1}\log|\operatorname{disc}F_0|\). For \(t\ne0,1\) in \(F_0\), put
\[
 R_{F_0}(t)=\frac1q\sum_{\substack{v\ \mathrm{finite}\\v(t)\ne0\ \mathrm{or}\ v(1-t)\ne0}}\log N v,
\]
where \(v\) denotes the integral valuation and \(N v\) the residue field cardinality.
\begin{hypothesis}\label{h:abc}
For every such \(F_0,t\) and integer \(r\ge1\),
\[
 h(t)\le\frac{r+2}{r+1}\bigl(R_{F_0}(t)+\delta_{F_0}\bigr)+C_{q,r},
 \qquad C_{q,r}=2^{\,2^{\,((q+3)!)^{160}(r+2)^2}} .
\]
\end{hypothesis}
This is the fixed-degree conjunct of the Alp\"oge--Anonymous--Claude statement \cite[lines 16--19, 42--44 and 64]{AAC}. Valuation one in its multiplicative convention means additive valuation zero. Sutherland's report \cite{MIT} records verification of the Lean statement. We isolate the mathematical transcription as a hypothesis. The report does not verify the arguments here.

\begin{proposition}\label{p:list}
Assume Hypothesis~\ref{h:abc}. Put \(Q_0=D[M:\mathbb Q]\). For every affine point in \(\mathcal B_D(M)\) with \(xz\ne0\),
\[
 h(x)\le 2\left(C_{Q_0,2n}+2\bigl(\delta_M+\log(2D)\bigr)\right).
\]
In particular the target list and the examples in Theorems~\ref{t:degree} and~\ref{t:closed} are effective.
\end{proposition}
\begin{proof}
Return to \(M\) itself and put
\[
 F_0=M(x),\quad a=[F_0:M],\quad b=[F_0(z):F_0],\quad
 k=m/\gcd(m,b),\quad t=-x^n .
\]
Here \(ab\le D\) and \(1-t=z^m\). The norm of \(z\) from \(F_0(z)\) satisfies \(N(z)^m=(1-t)^b\). Hence \(k\mid v(1-t)\) while \(n\mid v(t)\). At a pole \(v(t)=v(1-t)<0\), so \(nk\mid v(t)\) by coprimality. The masses of the finite zeros of \(t\), zeros of \(1-t\), and common poles are consequently bounded by \(h(t)/n,\ h(1-t)/k,\ h(t)/(nk)\), respectively. Indeed each mass times the indicated multiplicity is bounded by the corresponding sum with valuation multiplicity, and the product formula bounds that sum by the height. Since \(h(1-t)\le h(t)+\log2\),
\begin{equation}\label{eq:rad}
 R_{F_0}(t)\le\left(\frac1n+\frac1k+\frac1{nk}\right)h(t)+\frac{\log2}{k}.
\end{equation}

We use the relative generator estimate of Silverman \cite[Theorem 2]{SilGen},
\begin{equation}\label{eq:rel}
 \delta_{F_0}\le \delta_M+2(a-1)h(x)+\log a .
\end{equation}
For clarity, let \(I=\mathcal O_{F_0}+x\mathcal O_{F_0}\). The lattice with basis \(1,x,\ldots,x^{a-1}\) over \(\mathcal O_M\) lies in \(I^{a-1}\). Its discriminant is generated by the squared Vandermonde determinant \(\Delta\) of the conjugates of \(x\) over \(M\). Thus
\[
 (\Delta)\subseteq \mathfrak d_{F_0/M} N_{F_0/M}(I)^{2(a-1)}
\]
with \(\mathfrak d_{F_0/M}\) the relative discriminant. Locally the lattice inclusion multiplies the trace determinant by an integral square, and scaling the local ring by a generator of the fractional ideal multiplies that determinant by its squared norm. At each embedding of \(M\) the row corresponding to \(x_i\) has norm at most \(\sqrt a\max(1,|x_i|)^{a-1}\). Hadamard's inequality therefore bounds \(\log |N_{M/\mathbb Q}\Delta|\) by
\[
 q\log a+2(a-1)\sum_{\sigma:F_0\hookrightarrow\mathbb C}
                   \log\max(1,|\sigma x|).
\]
Taking norms in the ideal inclusion contributes the additional term \(-2(a-1)\log N_{F_0/\mathbb Q} I\), exactly the finite part of \(2q(a-1)h(x)\). The discriminant formula in the tower gives \eqref{eq:rel} after division by \(q\).

Since \(h(t)=nh(x)\), the combined coefficient of \(h(t)\) in \eqref{eq:rad} and \eqref{eq:rel} is
\[
 \theta=\frac{2a-1}{n}+\frac{n+1}{nk}
       =\frac{2a-1+j\gcd(m,b)}{n}.
\]
By \eqref{eq:worst}, \(2ak<(n+1)(k-1)\), exactly \(\theta<1\). Its numerator is integral with denominator \(n\), hence \(\theta\le1-1/n\). With \(r=2n\) the remaining coefficient satisfies
\[
 1-\frac{r+2}{r+1}\theta\ge\frac{1}{2n}.
\]
Use Hypothesis~\ref{h:abc} with \(q\le Q_0\) and divide by \(n\) to obtain the displayed bound.

To enumerate \(x\), take an integer upper bound \(H\) for the right side by rounding logarithms upwards. The primitive integral minimal polynomial of any candidate has degree at most \(Q_0\) and coefficients of absolute value at most \(2^{Q_0}\exp(Q_0H)\). Indeed its leading coefficient times the product of the maxima of one and the conjugate absolute values equals the exponential of its degree times the height, by the nonarchimedean Gauss norm formula. Expansion bounds each coefficient by the additional binomial factor. One may use \(4^{Q_0 H}\) for the exponential bound. For each root factor \(Z^m-1-x^n\) over \(M(x)\), retaining precisely those roots giving total degree at most \(D\) over \(M\). Add the unique point at infinity and solve \(x=0\) or \(z=0\) separately with the same degree test. This finite computation supplies \(R\) and the exclusions in the specialization proof. Enumeration and factorization as in Theorem~\ref{thm:obsinterpolation} finish the construction. The height bound is intended to prove termination.
\end{proof}

\subsection{Two independently varying exponents}
The same calculation gives a single finite set of possible nonzero coordinates as both exponents grow. In this last assertion the exponents may have common factors.

\begin{corollary}\label{c:large}
Assume Hypothesis~\ref{h:abc}. For fixed \(M,D\) there is a computable \(N_0\) such that for every \(m,n\ge N_0\) the nonzero solutions of
\[
 z^m=1+x^n,\qquad [M(x,z):M]\le D
\]
are precisely the pairs of roots of unity of the indicated field degree for which
\[
                 -x^n=\zeta,\qquad z^m=\zeta^{-1},
 \qquad \zeta\ \text{a primitive sixth root of unity}.
\]
Consequently the list of affine pairs in this range is periodic separately in each exponent, including the solutions with a zero coordinate.
\end{corollary}
\begin{proof}
In \eqref{eq:rad} replace \(nk\) by \(\operatorname{lcm}(n,k)\) at the poles. The total coefficient with \eqref{eq:rel} is now at most \(2D/n+D/m\), since \(1/k\le b/m\). For \(m,n\ge6D\) this is at most \(1/2\). Hypothesis~\ref{h:abc} with \(r=1\) gives
\[
 h(t)\le H_*:=4\bigl(C_{Q_0,1}+2(\delta_M+\log(2D))\bigr),\qquad
 h(x)\le H_*/n,\quad h(z)\le(H_*+\log2)/m ,
\]
where \(Q_0=D[M:\mathbb Q]\). In absolute degree at most \(Q_0\) a positive lower bound \(\eta\le1\) for positive heights is computable. Enumerate the polynomial bound above with \(H=1\). A nonzero number has height zero precisely when it is a root of unity, since all its powers then lie in the same finite list. To test this, if its order is \(l\), then \(\varphi(l)\le Q_0\) and \(l\le2Q_0^2\). The latter follows by multiplying \(\varphi(p^e)^2/p^e\ge1\) for all prime powers except \(2\), whose factor is \(1/2\). After removing zero and these roots of unity, approximate each remaining height until a positive lower bound is certified. Take the minimum together with one.

Choose \(N_0\ge6D\) greater than \((H_*+\log2)/\eta\). Both coordinates must be roots of unity. The two complex numbers \(-x^n,z^m\) have modulus one and sum one. Their real parts are therefore \(1/2\) and they are the two primitive sixth roots. The converse follows from \(\zeta+\zeta^{-1}=1\). For \(x=0\) one has \(z^m=1\), and for \(z=0\) one has \(x^n=-1\). All possible nonzero coordinates have order at most \(2Q_0^2\), so the least common multiple of the integers up to that bound is a period in either exponent.
\end{proof}

\section{Examples and limitations}\label{s:examples}
The first two examples show why both the projection and the placement of a point above the third value matter. The last one uses a place of good reduction to avoid the other fibres.

\subsection{Five Weierstrass points in genus four}
For \(W=\{0,1,2,3,4\}\) choose \(A=T,\ B=(T-1)(T-2)(T-3),\ H=T+1,\ N=1,\ c=3/50\) in \eqref{eq:pull} with \((\delta,\lambda)=(1,-1)\). Then
\[
\begin{aligned}
 50M_1&=-(T-4)(47T^2-118T+75),\\
 50M_{-1}&=53T^3-294T^2+553T-300.
\end{aligned}
\]
Both the quadratic and the cubic are irreducible modulo seven. Indeed their respective values at \(0,\ldots,6\), reduced modulo seven, are
\[
                (5,4,6,4,5,2,2),\qquad (1,5,5,4,5,4,4).
\]
Neither leading coefficient vanishes modulo seven. A reducible quadratic or cubic over the residue field would have a linear factor, so the reductions certify irreducibility over \(\mathbb Q\). The excluded double zero \(T=-1\) gives \(f(-1)=-20736/25\). Thus Lemma~\ref{lem:pull} gives exactly the five points \((w,0)\). In this case the reduced zero and pole divisors alone have degree four in total.

\subsection{Repeated first coordinates in genus six}
Take \(\mathcal A=\{(0,0),(0,1),(1,2),(1,3)\}\), and use
\[
\begin{aligned}
 T&=U+V,\qquad J(T)=(T^3-6T^2+17T)/12,\\
 A&=T(T-1),\qquad B=(T-4)(T-3)(T^2+3),\qquad H=T-2 .
\end{aligned}
\]
With \(N=1,\ c=2,\ (\delta,\lambda)=(1,-1)\) the equation is
\[
                 (V-J(T))^2=2AB(2AH^2-B)(2AH^2+B).
\]
Reducing modulo five and taking remainders of \(T^{25}-T\) gives the following table, in the order of the displayed factors.
\[
\begin{array}{l@{\qquad}l@{\qquad}c}
\toprule
 \text{Quartic} & \text{Remainder} & \gcd\\
\midrule
 T^4+2T^3+T^2-2T-1 & -T^3-T^2-T+1 & 1\\
 -2T^4-2T^3+T^2+T+1 & -2T^3+2T^2+T & 1\\
\bottomrule
\end{array}
\]
Every linear or irreducible quadratic factor over \(\mathbb F_5\) splits in \(\mathbb F_{25}\) and therefore divides \(T^{25}-T\). Each gcd thus excludes factors of degree at most two, proving irreducibility of the two quartics. At \(T=2\) the right side equals \(-10976\). The polynomial has degree fourteen with leading coefficient six. Since \(J\) takes values \(0,1,2,3\) at \(0,1,3,4\), Lemmas~\ref{lem:pull} and~\ref{lem:ell} give the original pairs and no other rational points.

\subsection{A local certificate in genus fifteen}
Use \(P=1+x^3,\ m=2,\ s=3,\ G=T^2+1,\ H=2T^2+1,\ F=T(T^9+2)\) and \(D=G^3H^2\). The equation
\[
                   Y^2=G(D^3+343F^3)
\]
has precisely \((0,\pm1)\) over \(\mathbb Q\). Indeed \(T^9+2\) is Eisenstein at two, and neither quadratic has a rational root. The product \(FGH\) is squarefree modulo seven, with unchanged degree, and the prohibited target values \(-1,2\) are units there. The right side has degree \(32\), leading coefficient \(4^3+343=407\) and gcd one with its derivative modulo \(17\). The local test applies with \(c=7\) and \(v=v_7\). In the notation of Theorem~\ref{thm:obsinterpolation} we have \(n=3,\alpha=5,r=u=2,d=10\), so \(L=16\) and \(g=15\). The numerator has only the rational zero \(0\), while \(D\) has none. At \(0\) both \(G\) and \(D\) equal \(1\), giving exactly the claimed two ordinates.

\subsection{Limitations and open problems}
A fixed projection of degree two cannot accommodate the three affine points \((0,0),(0,1),(0,2)\) over their original first coordinate. More generally a nonzero ordinate in the cyclic equation forces its entire orbit under \(\mu_m(K)\). These elementary obstructions concern the model. They disappear or change after a new choice of projection. The Weierstrass requirement itself gives the absolute bound \(h\le2g+2\) and excludes \(h=2g+1\), since a last remaining geometric branch point must be Galois fixed. Theorem~\ref{thm:sharp} attains every other cardinality when the projection can change. For the narrower class in Theorem~\ref{thm:prescribe}, the exact upper range remains open here. We make no optimality assertion for the lower bound on \(g\) or the interpolation bound on \(L\). The Faltings argument in Corollary~\ref{c:extension} does not itself compute the auxiliary points over the compositum. In the elliptic construction the field and the finite target are fixed together.

\section{Code and reproducibility}
The finite tests use exact algebra. The accompanying Python and SymPy scripts, archived in the computational companion \cite{CodeV5}, \href{https://doi.org/10.5281/zenodo.25401193}{doi:10.5281/zenodo.25401193}, illustrate the constructions and verify the small polynomial certificates on a CPU. From the root of that archive run
\begin{verbatim}
python3 src/prescribe_extended.py 4 '[[0,0],[1,0],[2,0],[3,0],[4,0]]'
python3 src/prescribe_extended.py --test
python3 src/check_favored.py
python3 src/check_degree.py
python3 src/prescribe.py 6 '[[0,0],[0,1],[1,2],[1,3]]'
\end{verbatim}
The extended script uses the four cases of Section~\ref{s:hyp}. The shorter script implements just the scalar method for \(g\ge\max(6,h+2)\). Use Python 3.10 or later and SymPy 1.14.0 with assertions enabled. Quoted fractions preserve exactness. The extended test covers one deterministic configuration for each of the 63 pairs \(4\le g\le10,\ 0\le h\le g+1\). It checks polynomial degrees, squarefreeness, leading square classes, rational roots, interpolation, the elliptic identity and exclusions at the even factors. It also verifies the genus-six and genus-fifteen certificates and rejects three invalid inputs. The output gives a first valid model. It does not implement comparison of branch configurations. The finite tests have no role in the general existence proof.

The independent script \texttt{check\_favored.py} enumerates the \(1024\) symmetric maps and the \(65\) proper nonzero subspaces in genus two. For the five actions constructed for \(h=1,2,3,4,6\), respectively, it finds \(4,13,8,25,65\) stable subspaces. It verifies a strictly positive lower bound for the average fixed-dimension gap in Lemma~\ref{l:favored} for each of them. With \(m\) the smaller dimension and \(M\) the larger, it uses \(\dim\ker D\le|\ker D|-1\) on the smaller side to bound mean rank below by \(m-(2^m-1)2^{-M}\). This check concerns linear algebra only. The package does not implement the search for twists over general number fields.

The script \texttt{check\_degree.py} tests \eqref{eq:worst}, the strict genus inequality, the height coefficient and the interpolation range for all \(1\le D<m\le64\). It also checks \eqref{eq:comparison} in genus two for a group generated by two disjoint transpositions and for the product of a symmetric group on three labels with a transposition on the remaining pair. These checks neither compute the large height bounds nor enumerate the target points.

\section{Provenance statement}
The manuscript was developed from the author's research materials with assistance from OpenAI ChatGPT and Codex for mathematical exploration, drafting, source comparison, exact polynomial tests and typesetting. The computations use deterministic symbolic arithmetic. Anthropic Claude added the citation of the archived code and the explanatory comments in its programs. No machine-checked proof or independent human verification is claimed.

\end{document}